\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,aliascnt}
\usepackage{microtype}
\usepackage{needspace,placeins}
\usepackage{enumitem,booktabs,array,graphicx,longtable}
\usepackage[table]{xcolor}
\definecolor{resultblue}{RGB}{36,87,125}
\definecolor{resultpale}{RGB}{239,245,249}
\definecolor{resultcopper}{RGB}{169,105,40}
\definecolor{resultteal}{RGB}{43,124,118}
\usepackage[colorlinks=true,linkcolor=resultblue,citecolor=resultblue,
 urlcolor=resultblue,pdfauthor={Eren Ercan},
 pdftitle={Quantum instrument identification and positive extension fibres}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\allowdisplaybreaks[2]
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{question}{theorem}
\newtheorem{question}[question]{Question}
\aliascntresetthe{question}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{question}{question}{questions}
\Crefname{question}{Question}{Questions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Herm}{Herm}
\DeclareMathOperator{\spanlin}{span}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Ad}{Ad}

\DeclareMathOperator{\diag}{diag}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Sop}{\mathcal S}
\newcommand{\Kblind}{\mathcal K}

\newcommand{\UCP}{\mathrm{UCP}}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Quantum instrument identification]{Sharp depth bounds for quantum instrument identification\\
and positive extension fibres}
\author[Eren Ercan]{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\usepackage{tikz}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp depth bounds for quantum instrument identification and positive extension fibres}}
\begin{document}

\begin{abstract}
We determine the quantum instruments compatible with every repeated
outcome law on a calibrated $d$-dimensional carrier. Their full family
is a spectrahedron fixed by the action of each adjoint branch on its
observable operator system. Words of length $d^2$ suffice, and strictly
positive binary instruments with fixed effects and aggregate channel
attain this bound for $d\ge2$. We also attain it with at most
$1+\lceil d/2\rceil$ Kraus operators in each branch, keeping both effects
and aggregate fixed. For $b\ge2$ outcomes the generic
comparison depth is $1+\lceil\log_b(d^2)\rceil$. With one invertible
Kraus operator per branch, the sharp depth is $2d-1$. For binary instruments with two Kraus
operators per branch we prove that the worst-case depth divided by
$d^2$ tends to one, even with the same aggregate channel and common
positive-definite effects. A cyclic difference set gives first
disagreement at $q^2+q+2$ in dimension $q+2$ for every prime power $q$.
One nonscalar effect
permits identification with two uses and coherent controls; a trace-dual
frame bounds the error in every later adaptive experiment.
For two projection commutants, we compute the full selective L\"uders
closure and the directions recovered by one coherent phase, including
all principal-angle multiplicities and endpoints. When one projection
has rank one, a singular Schur complement and Ando's numerical-radius
criterion describe every positive extension. We compute the least Choi rank of a completion and give a uniqueness
test on singular faces. The optimal positivity level is $\min(m,d-1)$ into $M_m$. One phase-controlled effect gives the diamond distance within the fibre.
\end{abstract}

\maketitle
\tableofcontents
\clearpage

{\small
\begin{longtable}{@{}p{.25\textwidth}p{.475\textwidth}p{.205\textwidth}@{}}
\caption{Principal results. Instruments act on one calibrated matrix
carrier $M_d$. Passive depth counts uses without intermediate control.}
\label{tab:principal-results}\\
\toprule
Data or hypothesis & Conclusion & Statement and proof\\
\midrule
\endfirsthead
\toprule Data or hypothesis & Conclusion & Statement and proof\\\midrule
\endhead
\rowcolor{resultpale}
All passive outcome words & Full positive equivalence fibre; branch restrictions on the observable operator system determine every word law
& \Cref{thm:instrument-equivalence}\\[3pt]
Arbitrary instruments & Sharp worst-case depth $d^2$; generic depth $1+\lceil\log_b(d^2)\rceil$
& \Cref{thm:instrument-sharp-depth,thm:instrument-generic-depth}\\[3pt]
\rowcolor{resultpale}
One invertible Kraus operator per branch & Sharp depth $2d-1$ for two or more outcomes
& \Cref{prop:instrument-efficient-depth,thm:one-sharp}\\[3pt]
Two Kraus operators per branch & Sharp leading constant one at fixed aggregate and effects & \Cref{thm:singer}\\[3pt]
At most $1+\lceil d/2\rceil$ & Full depth $d^2$ with fixed aggregate and effects & \Cref{thm:interp}\\[3pt]
Families of intervening channels & Observable system and dimensions on singular faces & \Cref{thm:control-family}\\[3pt]
A nonscalar effect and coherent controls & Two-use identification; diamond-norm and adaptive prediction bounds
& \Cref{thm:instrument-coherent-control,thm:instrument-stability}\\[3pt]
\rowcolor{resultpale}
Two projection commutants & Full passive closure and one-phase enlargement, with angle multiplicities and endpoints
& \Cref{thm:observations,prop:phase-singular}\\[3pt]
Rank-one projection & Every positive extension, sharp positivity level, strict certificates and idle-ancilla correspondence
& \Cref{thm:threshold,thm:completion,thm:minrank,thm:dual,thm:idle}\\[3pt]
\rowcolor{resultpale}
One additional phase effect & Reconstruction of the extension and its diamond distance
& \Cref{thm:diamond}\\
\bottomrule
\end{longtable}
}

\section{The observation and extension problems}\label{sec:introduction}

Repeated experiments test the state update caused by a measurement as
well as its immediate outcome probabilities. To determine what their
statistics fix, one must retain the space of effects reached by every
allowed future experiment. We study this space for complete quantum
instruments and for two projective measurement structures. In both
settings, the compatible operations form a completely positive extension
fibre. The observable space determines which part of that fibre remains
after sequential or coherent controls.

\subsection{Complete instrument identification}

A linear map is completely positive (CP) if every matrix amplification
preserves positive semidefinite matrices; it is UCP if it also preserves
the identity. An instrument $\Phi=(\Phi_a)_{a=1}^b$ consists of CP maps on
$M_d$ whose sum is trace preserving. Its adjoint is taken with respect
to the trace pairing. The initial states are \emph{calibrated}: a known
finite menu spans the Hermitian matrices, so equality of probabilities
is equivalent to equality of the corresponding effects. For a chronological word $w=a_1\cdots a_n$,
its effect is $E_w=\Phi_{a_1}^*\cdots\Phi_{a_n}^*(I)$.
Let $\mathcal O$ be the operator system spanned by all these effects,
and put $r=\dim\mathcal O$.

\begin{theorem}\label{thm:instrument-intro}
For instruments on the same carrier of dimension $d\ge2$, with calibrated
initial states, equality of all future outcome laws is equivalent to
agreement of every adjoint branch on $\mathcal O$.
The compatible instruments form a spectrahedron with linear constraints of direction
dimension $bd^2(d^2-r)$, or $(b-1)d^2(d^2-r)$ when the aggregate is fixed.
At strictly positive branch Choi matrices these are the dimensions of
the positive fibres.

Words of length $d^2$ suffice in every case, and this bound is attained
by strictly positive binary instruments with fixed effects and aggregate.
A second pair attains the same bound under the same common-data requirement
with Kraus ranks at most $1+\lceil d/2\rceil$.
For $b\ge2$, the generic comparison depth is
$1+\lceil\log_b(d^2)\rceil$. Within the class having one invertible
Kraus operator per branch, depth $2d-1$ is sufficient and is attained
by a binary pair. With two Kraus operators per branch the worst-case
binary depth is $(1+o(1))d^2$ even when both the positive-definite
effects and the aggregate are fixed. If one available effect is nonscalar,
calibrated unitary controls between two uses identify every branch.
For a full observable basis, the reconstruction error controls the
instrument diamond distance and all later adaptive causal experiments.
\end{theorem}

The full fibre and its operator-system domain are given in
\cref{thm:instrument-equivalence};
\cref{thm:instrument-sharp-depth,thm:instrument-generic-depth} prove the
sharp depth statements, and \cref{prop:instrument-efficient-depth} proves the
linear bound under the stated Kraus hypothesis.
\Cref{thm:one-sharp,thm:two-sharp,thm:singer} give the matching example and the
quadratic obstruction at the next rank. The intervention and quantitative conclusions
are \cref{thm:instrument-coherent-control,thm:instrument-stability}.
A calibrated spanning menu of initial states is sufficient throughout.
This makes the carrier identification part of the experimental data.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{instrument-flagship.pdf}
\caption{One positive family explains the gap between passive and controlled
identification. The displayed adjoint branches have fixed effects and
aggregate. Their Choi matrices are positive definite when
$3\varepsilon+\|K\|<1/2$. Passive words through length three are
independent of $K$, while the fourth word changes by $\varepsilon^3K$.
Three unitary conjugates of the first effect, together with the identity,
span $M_2$; the lower formula reconstructs $K$ from one controlled
second-use effect. The construction and its full-dimensional analogues
are proved in \cref{thm:instrument-sharp-depth,thm:instrument-coherent-control}.}
\label{fig:instrument-flagship}
\end{figure}
\FloatBarrier

\subsection{Two projection commutants}

Let $P,Q$ be orthogonal projections on $\C^d$. Write
\[
 \A=P'=\{X:XP=PX\},\qquad
 \B=Q',\qquad \Sop=\A+\B\subset M_d.
\]
The commutants are unital self-adjoint matrix algebras, and $\Sop$ is
an operator system with the matrix order inherited from $M_d$.
An \emph{effect} is a matrix $E$ with $0\le E\le I_d$.
The effects in $\A$ and $\B$ span $\Sop$.

There are two questions about these observations. First, a state may be
interrogated repeatedly using the projective measurements associated with
$P$ and $Q$. We ask which additional linear observations these sequential
experiments can recover. Second, a transformation may be known separately
on $\A$ and $\B$. We ask whether those data admit one completely positive
extension to the full matrix algebra. The same space $\Sop$ controls both
questions, although their positivity requirements are different.

The allowed sequential operations are the four selective L\"uders branches
\begin{equation}\label{eq:branches}
 \begin{aligned}
 &X\mapsto PXP,\quad X\mapsto P^\perp XP^\perp,\\
 &X\mapsto QXQ,\quad X\mapsto Q^\perp XQ^\perp,
 \qquad P^\perp=I-P,\ Q^\perp=I-Q.
 \end{aligned}
\end{equation}
Classical choices may depend on previous outcomes, and the terminal
readout is an effect in either $\A$ or $\B$. A second operation set
also permits coherent phases $e^{i\theta P}$ or $e^{i\theta Q}$.
These operations act on the specified $d$-dimensional carrier.

Use the real Hilbert--Schmidt inner product $\Tr(HK)$ on Hermitian
matrices. The \emph{blind space} of a set of effects is the orthogonal
complement of their real linear span. We write
$\Kblind=(\Sop_{\rm sa})^\perp$. Two states differ by a vector in
$\Kblind$ if and only if all static readout probabilities agree.

For the principal-angle notation, let
\[
 \mathcal H_{ab}=\{\xi:P\xi=a\xi,\ Q\xi=b\xi\},\qquad
 n_{ab}=\dim\mathcal H_{ab},\quad a,b\in\{0,1\}.
\]
The distinct eigenvalues $\lambda_j\in(0,1)$ of $PQP$ on $\ran P$
have multiplicities $m_j$. Each such eigenvalue contributes a
$2m_j$-dimensional block. We give the complete block construction in
\cref{sec:decomposition}.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:observations}
For arbitrary $P,Q\in M_d$, the real span of all effects obtained by finite
adaptive protocols using \eqref{eq:branches} and the static readouts is
$\Sop_{\rm sa}$. Its blind space is
\begin{equation}\label{eq:blind-intro}
 \Kblind=\{H=H^*:(2P-I)H+H(2P-I)=0,\
                         (2Q-I)H+H(2Q-I)=0\},
\end{equation}
with dimension
\begin{equation}\label{eq:blind-dimension}
 \dim_\R\Kblind=\sum_jm_j^2+
                 2(n_{00}n_{11}+n_{01}n_{10}).
\end{equation}
Let $U_\theta=e^{i\theta P}$ and suppose $\sin\theta\ne0$.
Then
\[
 \Sop_\theta=\Sop+U_\theta^*\B U_\theta
\]
has blind space
\begin{equation}\label{eq:endpoint-blind}
 (\Sop_{\theta,\rm sa})^\perp
 =\Kblind_{\rm end}
 =\{H\in\Kblind:[P,Q]H=0\}.
\end{equation}
This is the sum of the endpoint cross corners
$\mathcal H_{00}\leftrightarrow\mathcal H_{11}$ and
$\mathcal H_{01}\leftrightarrow\mathcal H_{10}$.
Every later finite adaptive composition of the L\"uders branches and
arbitrary $P$ and $Q$ phases still has observable span
$\Sop_\theta$. A single fixed $P$ phase with nonzero sine already attains
that span.
\end{theorem}

\begin{table}[!htbp]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.39\textwidth}p{.25\textwidth}p{.25\textwidth}@{}}
\toprule
Sector of the projection pair & Blind Hermitian dimension & After one phase\\
\midrule
\rowcolor{resultpale}
Generic angle $\lambda_j$, multiplicity $m_j$ & $m_j^2$ & $0$\\
$\mathcal H_{00}\leftrightarrow\mathcal H_{11}$ &
 $2n_{00}n_{11}$ & $2n_{00}n_{11}$\\
\rowcolor{resultpale}
$\mathcal H_{01}\leftrightarrow\mathcal H_{10}$ &
 $2n_{01}n_{10}$ & $2n_{01}n_{10}$\\
\bottomrule
\end{tabular}
\caption{All blind directions, including the commuting endpoints.
Selective L\"uders branches preserve the static observable span.
One nontrivial phase reveals every generic block, while the two endpoint
cross corners remain blind under the full declared operation set.}
\label{tab:blind}
\end{table}

The theorem describes linear spans and observational equivalence. It
does not identify the set of implementable effects with the entire
positive part of that span. This distinction is relevant when one asks
for a particular measurement rather than for identifiability.

The rank-one case also gives a calibration of quantum channels.
A linear map $\Lambda:M_d\to M_m$ is \emph{completely positive} (CP)
when $\id_{M_n}\otimes\Lambda$ preserves positivity for every $n$.
It is UCP when it is also unital. Its trace adjoint
$\Lambda_*:M_m\to M_d$ is then a completely positive trace-preserving
map, or quantum channel.

\Needspace{18\baselineskip}
\begin{theorem}\label{thm:rankone-intro}
Suppose $\rank P=1$, $\rank Q=k\in\{1,\ldots,d-1\}$ and
$0<\lambda=\Tr(PQ)<1$. Set
\[
 c=\sqrt{\lambda(1-\lambda)},\qquad C=i[P,Q].
\]
Then
\begin{equation}\label{eq:rankone-system}
 \Sop=\{X\in M_d:\Tr(CX)=0\},\qquad \rank C=2.
\end{equation}
Every Hermiticity-preserving map $\phi:\Sop\to M_m$ admits a CP extension
if and only if it is $\min(m,d-1)$-positive. This level is sharp whenever
$\min(m,d-1)\ge2$. The full extension fibre, including its singular
boundary, is given by \cref{thm:completion}.

If $\Lambda,\Gamma:M_d\to M_m$ are UCP and agree on $\Sop$, then, for
$Q_\theta=e^{-i\theta P}Qe^{i\theta P}$ and $\sin\theta\ne0$,
\begin{equation}\label{eq:diamond-intro}
 \norm{\Lambda_*-\Gamma_*}_\diamond
 =\frac{\norm{\Lambda(Q_\theta)-\Gamma(Q_\theta)}_\infty}
             {c|\sin\theta|}.
\end{equation}
One phase-controlled $Q$ effect therefore determines every ambient
extension uniquely from its two static restrictions.
\end{theorem}

Existence and identification have separate roles in this statement.
Two UCP restrictions agreeing on $\A\cap\B$ define a map on $\Sop$,
but that map need not be CP. The positive extension criterion decides
whether the fibre is nonempty. The additional phase datum selects its
unique compatible member when one exists.

\subsection{Related results and proof structure}

The finite-dimensional decomposition of two subspaces is classical
\cite{Halmos}; we include its construction to fix multiplicities and
endpoint conventions. The span of iterated instrument effects is the
standard observable space. Zhuravlev and Filippov characterize sequential
informational completeness by this span and establish obstructions for
sharp and binary L\"uders measurements \cite[Theorem~1 and
Propositions~1--2]{ZhuravlevFilippov}. The present observation calculation
keeps both full commutants, arbitrary switching, all angle multiplicities
and the coherent phase enlargement.

Finite-dimensional observable closure is established in quantum
finite-state equivalence checking \cite[Theorems~3.1 and~3.3, Appendix~A]{WangLiuYing}
and in conditional quantum model reduction
\cite[Section~III and Propositions~1--3]{GrigolettoTicozzi}.
A different question is how to average
the records for a given random phase reused throughout a circuit
\cite{Shared}, or how to implement a prescribed group of processes
by a finite quantum program \cite{Program}. Here the branch maps
themselves are unknown.
The counting bound $\lceil\log_b(d^2)\rceil$ for sequential state tomography
appears in \cite[Proposition~3]{ZhuravlevFilippov}, together with binary
qubit constructions attaining it. Our instrument comparison varies every
branch on one calibrated carrier; it describes the full positive
all-word fibre and proves its locally sharp test depth, including
maximal generic growth in every dimension. The coherent-control result
specifies how the instrument's own effects can serve as the output
measurement. Instrument tomography with independently generated
preparation and readout families is developed in
\cite{RudingerEtAl}. The final error estimate uses the instrument's
joint classical-quantum channel to retain arbitrary ancillary controllers.

The positive extension problem for partially specified quantum operations
is treated systematically by Heinosaari, Jivulescu, Reeb and Wolf
\cite{HJRW}. Our completion formula uses Ando's numerical-radius theorem
\cite{Ando} after a singular Schur complement. Its rank-one cone
decomposition is the equal-Gram, block-Toeplitz argument in
Hildebrand \cite[Lemma~9.3]{Hildebrand} and the generalized
Kalman--Yakubovich--Popov framework \cite{PipeleersVandenberghe}.
We retain all unconstrained rows in that decomposition, which makes
the extension criterion and its optimal finite positivity level explicit.
The channel norm calculation uses the standard diamond norm and
hybrid argument \cite{Watrous}, with a rank-one factorization that makes
the norm computable.

\section{The complete fibre of repeated instrument observations}
\label{sec:instrument-equivalence}

For a repeated instrument, the effects of its outcome words generate the
operator system on which each branch is determined. Prefixing a word
applies one adjoint branch, so stabilization of this system determines
all later words. Keeping the Choi inequalities then describes the full
positive family of instruments with the same observations.

Let $\mathcal B$ be an outcome set of size $b$, and let
$\Phi=(\Phi_a)_{a\in\mathcal B}$ be an instrument on $M_d$.
Thus each $\Phi_a$ is CP and $\sum_a\Phi_a$ is trace preserving.
Write $T_a=\Phi_a^*$ and $D=d^2$.
The same instrument acts at every use on the specified carrier.
An outcome word $w=a_1\cdots a_n$ is written in chronological order, so
\begin{equation}\label{eq:instrument-word-effect}
 E_w=T_{a_1}\cdots T_{a_n}(I),\qquad
 \Pr_\Phi(w\mid\rho)=\Tr(\rho E_w),\qquad E_\varnothing=I.
\end{equation}
The initial states are calibrated: all density matrices may be used,
or one fixed finite menu spans $\Herm_d$.
This condition turns equality of probabilities into equality of the
effects $E_w$ on a common, known matrix carrier.

Define the complex operator systems
\begin{equation}\label{eq:observable-filtration}
 \mathcal O_j=\spanlin_\C\{E_w:|w|\le j\},\qquad
 \mathcal O=\spanlin_\C\{E_w:w\in\mathcal B^*\}.
\end{equation}
The words give Hermitian spanning sets, so their complex dimensions equal
the real dimensions of their Hermitian parts. Since
$\sum_aT_a(I)=I$, appending a letter gives
$E_w=\sum_a E_{wa}$. Hence words of length $j$ already span
$\mathcal O_j$. Prefixing a letter gives the other useful identity:
\begin{equation}\label{eq:observable-recursion}
 \mathcal O_{j+1}=\mathcal O_j+\sum_aT_a(\mathcal O_j).
\end{equation}
Once two consecutive spaces agree, every later space agrees with them.
Put
\[
 r=\dim_\C\mathcal O,\qquad
 \ell=\min\{j:\mathcal O_{j+1}=\mathcal O_j\}.
\]
Then $\mathcal O_\ell=\mathcal O$ and $\ell\le r-1\le D-1$.

\begin{theorem}\label{thm:instrument-equivalence}
Let $\Phi$ be a $b$-outcome instrument on $M_d$, with observable system
$\mathcal O$ and stabilization index $\ell$. For another instrument
$\Psi=(\Psi_a)$ on the same calibrated carrier and outcome set, the
following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $\Pr_\Psi(w\mid\rho)=\Pr_\Phi(w\mid\rho)$ for every word and
every calibrated initial state;
\item these equalities hold for words of length at most $\ell+1$;
\item $(\Psi_a^*-\Phi_a^*)|_{\mathcal O}=0$ for every outcome $a$.
\end{enumerate}
Consequently words of length at most $d^2$ always decide equality of all
future outcome laws.

The complete equivalence fibre is the spectrahedron
\begin{equation}\label{eq:instrument-equivalence-fibre}
 \left\{(J_a)_a:J_a\ge0,\quad
        \Psi_a^*(F)=T_a(F)\ \ (F\in\mathcal O, a\in\mathcal B)\right\},
\end{equation}
where $J_a$ is the Choi matrix of $\Psi_a$.
The affine constraints alone have direction space of real dimension $bD(D-r)$.
If the aggregate channel is also fixed, the dimension is
$(b-1)D(D-r)$. Each is the dimension of the positive fibre whenever
every reference branch Choi matrix is positive definite.

With fixed aggregate, this is precisely the UCP extension fibre of the
reference map from the operator system
\begin{equation}\label{eq:instrument-operator-system}
 \mathcal S_{\mathcal O,b}
 =\mathcal O^{\oplus b}
  +\{X\oplus\cdots\oplus X:X\in M_d\}
 \subset M_d^{\oplus b},
 \qquad
 \dim_\C\mathcal S_{\mathcal O,b}=D+(b-1)r.
\end{equation}
\end{theorem}

\begin{proof}
Let $F_w$ denote the word effects of $\Psi$, and put $S_a=\Psi_a^*$.
Suppose that the effects agree through length $\ell+1$.
For $|w|\le\ell$,
\[
 S_a(E_w)=S_a(F_w)=F_{aw}=E_{aw}=T_a(E_w).
\]
These $E_w$ span $\mathcal O$, proving (iii).
Conversely, $\mathcal O$ is invariant under every $T_a$ by
\eqref{eq:observable-recursion}. Starting from $I\in\mathcal O$,
induction on word length therefore gives $F_w=E_w$ under (iii).
The calibrated preparations equate effect equality with probability
equality, proving the equivalence. The dimension bound on $\ell$ proves
the universal test depth.

Condition (iii) is linear in the branch maps. Since $I\in\mathcal O$,
it already fixes every effect $\Psi_a^*(I)=T_a(I)$ and hence fixes
normalization. Complete positivity is $J_a\ge0$, giving
\eqref{eq:instrument-equivalence-fibre}. A Hermiticity-preserving map
vanishing on an $r$-dimensional Hermitian subspace has $D(D-r)$ real
parameters. The $b$ branches are independent until their sum is fixed;
then the last branch variation is the negative sum of the first $b-1$.
Positive definite Choi matrices admit a relative neighbourhood in every
one of these directions. At a boundary point the positive fibre
may have smaller dimension.

For the final assertion, identify the instrument with the UCP map
\[
 \Lambda_\Phi(X_1\oplus\cdots\oplus X_b)=\sum_aT_a(X_a).
\]
Its restriction to $\mathcal O^{\oplus b}$ fixes every $T_a|_{\mathcal O}$;
its restriction to the diagonal $M_d$ fixes the aggregate adjoint.
Conversely these restrictions fix $\Lambda_\Phi$ on their sum.
Their intersection is the diagonal copy of $\mathcal O$, which proves
the dimension formula and the claimed equality of extension fibres.
\end{proof}

For a fixed aggregate binary qubit instrument, the dimensions in the
theorem are $12,8,4,0$ as $r=1,2,3,4$. These describe every future word,
with the original Choi inequalities retained. In particular, the
twelve-dimensional first-observation direction space in
\cref{prop:instrument-fibres} can shrink as later observations enlarge
$\mathcal O$. It disappears when $\mathcal O=M_2$.

\begin{proposition}\label{prop:instrument-minimal-depth}
Suppose $b\ge2$, every branch of $\Phi$ has positive definite Choi matrix,
and $\ell\ge1$. In every neighbourhood of $\Phi$ there are instruments
with the same effects and aggregate channel that agree with $\Phi$ on
all words of length at most $\ell$ and disagree at length $\ell+1$.
Thus the reference-dependent test depth in
\cref{thm:instrument-equivalence} is locally optimal.
\end{proposition}

\begin{proof}
Choose a Hermitian linear functional $f$ that vanishes on
$\mathcal O_{\ell-1}$ and is nonzero on some $E_w\in\mathcal O_\ell$.
Such a word may be chosen with $|w|=\ell$. For a nonzero Hermitian $K$,
put $\Delta(X)=f(X)K$. Perturb two distinct adjoint branches by
$T_a+t\Delta$ and $T_c-t\Delta$.
Their sum and their values at $I$ remain fixed. For sufficiently small
real $t$, strict Choi positivity remains valid for both branches.
Induction shows that all word effects through length $\ell$ are
unchanged, because each application then uses an element of
$\mathcal O_{\ell-1}$. The effect of $aw$ changes by
$t f(E_w)K\ne0$.
\end{proof}

One can find the observable system without enumerating exponentially
many words. Begin with the basis $\{I\}$; for each accepted word effect
$E_w$, test its $b$ prefixes $E_{aw}$ and retain a prefix whenever it
increases the span. At most $D$ effects enter the basis, and at most
$bD$ word effects are queried. When the queue is exhausted,
\eqref{eq:observable-recursion} proves invariance, so the resulting span
is $\mathcal O$. A calibrated menu of $D$ independent states determines
each queried effect. The linear constraints in
\eqref{eq:instrument-equivalence-fibre} then give the whole compatible
positive family; when $r=D$, they recover every branch uniquely.

\section{Sharp worst-case depth and the full generic family}
\label{sec:instrument-depth}

The quadratic test depth is attained inside the positive interior. This
avoids relying on a singular branch or an inaccessible perturbation.

\begin{theorem}\label{thm:instrument-sharp-depth}
For every $d\ge2$, there are binary instruments on $M_d$ with strictly
positive branch Choi matrices for which words of length $d^2$ are
necessary to decide equality of all future outcome laws. The examples
have fixed effects and the fixed aggregate channel
$\rho\mapsto\Tr(\rho)I_d/d$.
\end{theorem}

\begin{proof}
Let $D=d^2$ and choose a Hilbert--Schmidt orthonormal basis
$B_1,\ldots,B_{D-1}$ of the traceless Hermitian matrices. In particular,
$\norm{B_j}_\infty\le1$. Let
$\mathcal D(X)=\Tr(X)I_d/d$ denote the depolarizing map, and define
\begin{equation}\label{eq:cyclic-instrument}
 \begin{aligned}
 T_0(I)&=\tfrac12 I+\varepsilon B_1,\qquad
 T_0(B_j)=\varepsilon B_{j+1}\quad(1\le j<D-1),\\
 T_0(B_{D-1})&=0,\qquad T_1=\mathcal D-T_0.
 \end{aligned}
\end{equation}
The input-first Choi matrices of these Heisenberg maps are
\begin{equation}\label{eq:cyclic-choi}
 J(T_0)=\frac{I_{d^2}}{2d}+\varepsilon A_d,\qquad
 J(T_1)=\frac{I_{d^2}}{2d}-\varepsilon A_d,
 \quad
 A_d=\frac{I_d}{d}\otimes B_1+
             \sum_{j=1}^{D-2}B_j^{\mathsf T}\otimes B_{j+1}.
\end{equation}
Thus both are positive definite whenever
\begin{equation}\label{eq:cyclic-positive-domain}
 0<\varepsilon<\frac{1}{2d(D-2+1/d)}.
\end{equation}
Their sum is the Choi matrix of $\mathcal D$, and
$T_0(I)+T_1(I)=I$, so their trace adjoints form an instrument.

The filtration is
\[
 \mathcal O_j=\spanlin\{I,B_1,\ldots,B_j\}
       \quad(0\le j\le D-1).
\]
Indeed, both branches preserve the indicated one-step growth, and
$T_0^j(I)$ has coefficient $\varepsilon^j$ on $B_j$.
Now change only $T_0(B_{D-1})$ to $aK$ and change $T_1$ oppositely,
where $K\ne0$ is Hermitian. Writing
$\mu=1/(2d)-\varepsilon(D-2+1/d)>0$, both perturbed Choi matrices stay
positive definite if $|a|\norm K_\infty<\mu$.
Every word through length $D-1$ is unchanged, while
\[
 E_{0^D}^{(a)}-E_{0^D}^{(0)}=a\varepsilon^{D-1}K.
\]
The effects and aggregate remain fixed throughout this positive family.
\end{proof}

For qubits a Pauli-coordinate version makes the four-use obstruction
particularly explicit. Let $X,Y,Z$ be the standard Pauli matrices, take $\varepsilon>0$, and set
\begin{equation}\label{eq:qubit-cycle}
 T_0(I)=\tfrac12I+\varepsilon Z,\quad
 T_0(Z)=\varepsilon X,\quad T_0(X)=\varepsilon Y,\quad
 T_0(Y)=K,\qquad T_1=\mathcal D-T_0.
\end{equation}
The whole four-real-parameter Hermitian variable $K$ is retained. Its
positive domain is
\begin{equation}\label{eq:qubit-cycle-positive}
 0\le \frac{I_4}{4}+\frac{\varepsilon}{2}
       (I\otimes Z+X\otimes Y+Z\otimes X)
       -\frac12Y\otimes K
 \le\frac{I_4}{2}.
\end{equation}
The sufficient open domain $3\varepsilon+\norm K_\infty<1/2$ is
strictly positive. At $\varepsilon=1/12$, all $\norm K_\infty<1/4$
are allowed, and the Choi margin is at least
$1/8-\norm K_\infty/2$.
All effects through three uses are independent of $K$, while
\begin{equation}\label{eq:qubit-fourth-effect}
 E_{0000}^{(K)}-E_{0000}^{(0)}=\varepsilon^3K.
\end{equation}
Thus the entire four-dimensional ambiguity after three uses becomes
visible at the fourth use.

The generic depth has a different dependence on dimension. Here
``generic'' refers to a nonempty Zariski-open subset of the real affine
space of normalized Hermiticity-preserving branch maps. The assertion
below includes its intersection with the strictly positive Choi region.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:instrument-generic-depth}
Let $d\ge2$ and $b\ge2$. On a nonempty Zariski-open subset of the full
normalized $b$-outcome instrument source,
\begin{equation}\label{eq:generic-observable-growth}
 \dim\mathcal O_j=\min(d^2,b^j)\qquad(j\ge0).
\end{equation}
This subset is dense in the strictly positive region. In that region,
the local comparison depth is
\begin{equation}\label{eq:generic-instrument-depth}
 1+\left\lceil\log_b(d^2)\right\rceil.
\end{equation}
In particular, three uses generically identify a binary qubit instrument,
and four uses are necessary in the worst case.
\end{theorem}

\begin{proof}
Words of length $j$ span $\mathcal O_j$, giving the upper bound
$\min(D,b^j)$. Put $L=\lceil\log_bD\rceil$, so
$b^{L-1}<D\le b^L$.

The ranks must be attained simultaneously at every word length. A
truncated word tree first makes the shorter effects independent. We
then move the resulting maps into the Choi-positive interior while
preserving their nonzero rank minors.

We first construct normalized Hermiticity-preserving maps attaining all
these ranks. Let $V=\Herm_d$, regarded as a real vector space with
distinguished vector $I$. In $\R^{\mathcal B^L}$, let $u_w$ be the
indicator vector of the leaves beginning with $w$. Thus
$u_w=\sum_a u_{wa}$, and $u_\varnothing$ is the all-ones vector.
Choose a surjective linear map
$\pi:\R^{\mathcal B^L}\to V$ with $\pi u_\varnothing=I$ that is
injective on the span of the $b^{L-1}$ independent vectors $u_w$ with
$|w|=L-1$. Such a map exists because $b^{L-1}<D\le b^L$:
choose images of a basis of this subspace independently, respecting its
nonzero distinguished vector, and extend the images to span $V$.
Put $v_w=\pi u_w$.

Define each real linear map $T_a$ on the independent vectors $v_w$ of
length $L-1$ by $T_a(v_w)=v_{aw}$, and extend it to all of $V$.
For every shorter word the prefix-sum identities imply the same relation.
In particular, $\sum_aT_a(I)=\sum_av_a=I$.
Extending complex linearly gives normalized Hermiticity-preserving maps
whose word effects are $v_w$ through length $L$.
The effects of length $j<L$ are independent, and the leaf effects span
$V$, as required.

Each rank assertion is the nonvanishing of a minor whose entries are
polynomials in the branch coefficients. The preceding construction
therefore makes their simultaneous locus nonempty and Zariski open.
To see explicitly that it meets the positive interior, interpolate the
constructed maps with $T_a^0(X)=\Tr(X)I/(bd)$. The latter have Choi
matrix $I_{d^2}/(bd)>0$. For all sufficiently small interpolation
parameters, every branch remains strictly positive. Each chosen minor
is a nonzero polynomial on the interpolation line, because it is nonzero
at the constructed endpoint, so all but finitely many of these small
parameters retain every desired rank. A proper algebraic subset has
empty interior, giving density throughout the positive region.

Thus $\mathcal O_L=M_d$ while $\mathcal O_{L-1}\ne M_d$.
Apply \cref{thm:instrument-equivalence,prop:instrument-minimal-depth}.
\end{proof}

\subsection{One invertible Kraus operator per branch}

The restriction to one Kraus operator changes the growth argument.
Products of observed effects can be used because a branch transports
multiplication through its invertible effect. This replaces the chain
of linear spaces by a chain of finite-dimensional $C^*$-algebras.

\begin{proposition}\label{prop:instrument-efficient-depth}
Let $d\ge2$, let the outcome set be finite, and consider two instruments
\[
 \Phi_a(\rho)=A_a\rho A_a^*,\qquad
 \Psi_a(\rho)=B_a\rho B_a^*
\]
on $M_d$, each with one Kraus operator per branch and positive-definite
effects. If their calibrated outcome laws agree through length $2d-1$,
then they agree at every length.
\end{proposition}

\begin{proof}\label{proof:instrument-efficient-depth}
Write $T_a(X)=A_a^*XA_a$, $E_a=T_a(I)$, and
$\mathcal A_j=C^*(E_w:|w|\le j)$. The effects are positive definite,
so every $A_a$ is invertible. For arbitrary $X,Y\in M_d$,
\begin{equation}\label{eq:instrument-twisted-product}
 T_a(XY)=T_a(X)E_a^{-1}T_a(Y).
\end{equation}
For $j\ge1$, $E_a^{-1}\in\mathcal A_j$. If
$\mathcal A_j=\mathcal A_{j+1}$, then $T_a$ maps every generating
effect of $\mathcal A_j$ into $\mathcal A_j$.
Equation \eqref{eq:instrument-twisted-product}, applied to products of generators,
shows that $T_a(\mathcal A_j)\subset\mathcal A_j$. Thus the algebra
chain is constant after its first equality. If
$\mathcal A_0=\mathcal A_1=\C I$, all effects are scalar and the same
conclusion holds directly.

A chain of unital $C^*$-subalgebras of $M_d$ has at most $2d-2$
strict inclusions \cite[Lemma~3.5]{JaquesRahaman}. Hence the first
equality occurs at some $j\le2d-2$. To recall the finite-dimensional
count, write $A\cong\bigoplus_iM_{n_i}\otimes I_{m_i}$ and use
$\chi(A)=\sum_i(2n_i-1)$. At a maximal proper inclusion one either
splits a simple block or identifies two equal-size blocks; each move
reduces $\chi$ by at least one. Since $\chi(M_d)=2d-1$ and
$\chi(\C I)=1$, the asserted count follows.

Equality through length $j+1$ first gives
$B_a^*B_a=A_a^*A_a$, so $B_a=U_aA_a$ for a unitary $U_a$.
For every $|w|\le j$, equality of the effects for $w$ and $aw$ gives
\[
 A_a^*U_a^*E_wU_aA_a=A_a^*E_wA_a.
\]
Invertibility implies $[U_a,E_w]=0$, hence $U_a$ commutes with
$\mathcal A_j$. The two adjoint branches therefore agree on
$\mathcal A_j$. This algebra contains $I$ and is invariant under all
branches, so induction gives equality of every word effect.
\end{proof}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{instrument-depth.pdf}
\caption{Observable growth for binary instruments. Left: the
positive qubit family \eqref{eq:qubit-cycle} gains the directions
$Z,X,Y$ successively. The entire variable $K$ first appears in a
fourth-use effect, with coefficient $\varepsilon^3$.
Right: in dimension $d$, the generic rank is $\min(d^2,2^j)$, whereas
the positive family \eqref{eq:cyclic-instrument} has rank $\min(d^2,j+1)$.
One further use tests the action on the final new direction. The plotted
comparison uses $d=4$; both formulae hold in every dimension.}
\label{fig:instrument-depth}
\end{figure}
\FloatBarrier

\section{The change from one Kraus operator to two}
Write $L_s(d)$ for the least uniform comparison depth for binary instruments
on $M_d$ with positive-definite effects and at most $s$ Kraus operators
per branch. Only the outcomes on a calibrated carrier are recorded.

\begin{theorem}\label{thm:one-sharp}
For $d\ge2$, $L_1(d)=2d-1$. The same worst-case depth holds for each
finite number of outcomes $b\ge2$ with invertible single-Kraus branches.
\end{theorem}
\begin{proof}
Let $P=e_1e_1^*$ and take $E_0=(16I-7P)/25$, $E_1=I-E_0$.
Define a real orthogonal matrix $W$ by
\[
 We_j=e_{j+1}\ (j<d-1),\qquad
 We_{d-1}=\tfrac35e_1+\tfrac45 e_d,\qquad
 We_d=-\tfrac45e_1+\tfrac35 e_d .
\]
Use the Kraus matrices $A_a=W^*E_a^{1/2}$. The observable algebra
$\mathcal A_j$ of \cref{prop:instrument-efficient-depth} satisfies
\[
 \mathcal A_{j+1}= C^*(P,W\mathcal A_j W^*),\qquad
 \mathcal A_j=C^*(W^i P W^{-i}:0\le i<j)
\]
with unital generation understood. Indeed $P$ is already determined
by $E_0$. Multiplication on both sides by $E_0^{-1/2}$ recovers
$W E_w W^*$ from $E_{0w}$. The converse follows by applying either branch.

The first $d-1$ orbit projections generate the diagonal algebra.
For $1\le k\le d-1$ the vector $W^{d-2+k}e_1$ is supported on
$e_1,\ldots,e_k,e_d$, with coefficients $3/5$ at $e_k$ and
$(4/5)(3/5)^{k-1}$ at $e_d$. This follows immediately by shifting
the preceding vector. Taking corners with diagonal projections thus
joins index $k$ to $d$ in turn. In particular the reflection
$R=I-2e_{d-1}e_{d-1}^*$ commutes with $\mathcal A_{2d-3}$
and fails to commute with $\mathcal A_{2d-2}$.

Replace $A_0$ by $RA_0$. Induction gives unchanged word effects through
length $2d-2$. Some generating word effect of length $2d-2$ fails
to commute with $R$, and prefixing it with zero detects the change
by invertibility. For more outcomes split the unchanged branch into
positive scalar multiples whose sum is the original branch map.
Every refined word acquires the corresponding positive scalar factor.
Apply \cref{prop:instrument-efficient-depth} for the upper bound.
\end{proof}

\begin{theorem}\label{thm:two-sharp}
If $p,q\ge2$ are coprime and $p+q\le d$, two binary instruments
with the same positive-definite effects and two Kraus operators per
branch can first disagree at length $pq+2$. Consequently
\[
 \frac14\le\liminf_{d\to\infty} L_2(d)/d^2
 \le\limsup_{d\to\infty} L_2(d)/d^2\le1.
\]
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.87cm,y=.72cm,font=\small]
\foreach \i in {0,...,11}{
 \pgfmathtruncatemacro{\a}{mod(\i,3)}
 \pgfmathtruncatemacro{\b}{mod(\i,4)}
 \node[text=resultblue] at (\i,.84) {$\i$};
 \node[draw=resultteal,fill=resultpale,rounded corners=1.5pt,minimum width=.74cm] at (\i,0) {$\a,\b$};
 \ifnum\i<11\draw[->,resultblue](\i+.43,0)--(\i+.57,0);\fi}
\node[anchor=east] at (-.55,.84) {shifts};
\node[anchor=east] at (-.55,0) {indices};
\draw[<-,resultcopper,thick](0,-.43)--(0,-1)node[right]{$T_1(E_0)$};
\draw[->,resultcopper,thick](11,-.43)--(11,-1)node[left]{next $T_0$ distinguishes the signs};
\end{tikzpicture}
\caption{For cycles of lengths three and four, the first differing word
has length $2+11+1=14$. Branch one can retain a pair, delete it, or create the initial pair. Only branch zero advances both indices.}
\end{figure}

\begin{proof}
Use disjoint coordinate cycles $a_0,\ldots,a_{p-1}$ and
$b_0,\ldots,b_{q-1}$, with cyclic successor permutation $S$ fixing
any unused coordinates. Write $F=\operatorname{span}\{a_0,b_0\}$
and identify each index with its basis vector. Put
$E_0=(16I-7a_0a_0^*)/25$, $E_1=I-E_0$, $D_j=E_j^{1/2}$.
For $\sigma=\pm1$ take real unit vectors
\[
 g_{a_{p-1}}=(3,4)/5,\qquad
 g_{b_{q-1}}=(3,4\sigma)/5,\qquad g_i=(1,0)\quad\text{otherwise}.
\]
Let $G_\sigma$ be their Gram matrix and let $U$ act on $F$ by
$\frac15\left(\begin{smallmatrix}3&-4\\4&3\end{smallmatrix}\right)$.
Write $P_F$ for the projection onto $F$ and extend $U$ by zero.
Use the adjoint branches
\[
 T_0^\sigma(X)=D_0 S(G_\sigma\circ X)S^*D_0,\qquad
 T_1(X)=D_1(U^*XU+P_F^\perp X P_F^\perp)D_1.
\]
Here $\circ$ is entrywise multiplication. The two coordinate functions
of $g_i$ give two diagonal Kraus matrices for the Schur multiplier,
and the displayed summands give two for the second branch. Both pairs
are linearly independent and the effects are $E_0,E_1$.

The only coefficient that depends on the sign, up to transposition, is
the multiplier at $(a_{p-1},b_{q-1})$. It is $1$ or $-7/25$.
Starting at the identity, a diagonal input remains diagonal under
branch zero. Branch one first produces an off-diagonal entry in
$T_1(E_0)$ at $(a_0,b_0)$ because the two diagonal values there differ.
For an arbitrary input it deletes the cross terms between $F$ and
$F^\perp$ and scales entries within $F^\perp$. Its only possible new
off-diagonal position lies in $F$. Branch zero advances both indices
by one with a nonzero multiplier.

Thus after $n\ge2$ operations the off-diagonal support lies among
$(a_{t\bmod p},b_{t\bmod q})$, $0\le t\le n-2$, and their transposes.
The first time the distinguished pair can appear is $t=pq-1$.
The signs therefore give equal effects through length $pq+1$.
In $(T_0^\sigma)^{pq}T_1(E_0)$ the nonzero initial off-diagonal
entry reaches that pair and the last operation multiplies it differently.
The calibrated menu detects the resulting difference. Choose consecutive
integers with sum $d$ or $d-1$ to get the lower limit, and apply
\cref{thm:instrument-equivalence} for the upper bound.
\end{proof}

\subsection{The sharp leading constant}

The preceding real example advances a pair of indices. We can instead
move a rank-one projection through almost $d^2$ distinguishable positions.
The difficulty is to test the last position by two pure states that agree
at every earlier position. One extra dimension normalizes these states
without affecting the orbit.

\begin{theorem}\label{thm:singer}
Let $q$ be a prime power and $d\ge q+2$. There are two binary
instruments on $M_d$ with the same aggregate channel, the same
positive-definite effects and Kraus rank two in each branch whose
first differing word has length $q^2+q+2$. Consequently
\[
 \lim_{d\to\infty}\frac{L_2(d)}{d^2}=1 .
\]
The limit remains one if the two instruments are required to share
their effects and aggregate and to have rank two in both branches.
\end{theorem}
\begin{proof}
Set $m=q+1$ and $N=q^2+q+1$. Take a set $D\subset\mathbb Z/N$
of size $m$ in which each nonzero difference occurs once. We recall
Singer's construction \cite{Singer}. The cyclic group
$\mathbb F_{q^3}^\times/\mathbb F_q^\times$ acts regularly on the
points of the projective plane over $\mathbb F_q$. Take the points of
a projective line. No nonidentity element stabilizes its two-dimensional
vector space, since a representative outside the ground field generates
the cubic extension. Distinct translates meet in one point, giving the
difference property.

On $\C^m$ let $u$ be the all-ones column,
$Z=\diag(\exp(2\pi i a/N):a\in D)$ and $B=\rho Z$ with $0<\rho<1$.
For every integer $j$,
\begin{equation}\label{eq:diff-flat}
 |u^* Z^j u|^2=m-1+N\mathbf1_{N\mid j}.
\end{equation}
Indeed the off-diagonal terms sum all nonzero characters evaluated at
$j$. Set
\[
 G=\sum_{j\ge0}B^j uu^*(B^*)^j,\qquad
 A_0=G^{-1/2}BG^{1/2},\qquad v_0=G^{-1/2}u .
\]
The first $m$ columns $B^ju$ are a Vandermonde basis. Thus $G>0$.
Whitening $G-BGB^*=uu^*$ gives $I-A_0A_0^*=v_0v_0^*$.
Extend $A=A_0\oplus I_{d-m}$ and $v=v_0\oplus0$, put $P=vv^*$,
and write $X_j=A^jP(A^*)^j$.

Choose $a=Z^{N-1}u$ and $b=\sqrt{m-1}\,e_1$. Extend
$\lambda G^{1/2}a$ and $\lambda G^{1/2}b$ to unit vectors $x,y$
by filling one extra coordinate, with $\lambda>0$ small enough for
both. Then $A^jv=(G^{-1/2}B^ju)\oplus0$, so
\begin{equation}\label{eq:singer-signal}
 x^*X_jx-y^*X_jy=\lambda^2\rho^{2j} N\mathbf1_{j\equiv N-1\pmod N}.
\end{equation}
The extra coordinate permits the same scale on both vectors.
The functionals also agree on $I$.

Use the two adjoint branches
\[
 T_0(X)=\tfrac12 AXA^*+\tfrac14(x^*Xx)P,\qquad
 T_1(X)=\tfrac12 X+\tfrac14(y^*Xy)P .
\]
Interchange $x,y$ in the second instrument. Their sum is unchanged
and unital. The effects are $I/2\mp P/4$, between $I/4$ and
$3I/4$. Each branch has an invertible Kraus operator and a nonzero
rank-one Kraus operator, hence Choi rank two.

All length-$l$ effects for $l\ge1$ lie in
$\spanlin\{I,X_0,\ldots,X_{l-1}\}$, since $AX_jA^*=X_{j+1}$
and $AA^*=I-P$. Both instruments agree through length $N$ by
\eqref{eq:singer-signal}. In $T_0^N(I)$ the coefficient produced
at $X_{N-1}$ is $-2^{-(N+1)}$, obtained from $-P/4$ by $N-1$
shifts. All lower terms have zero response difference. Prefixing
one more zero therefore distinguishes the instruments.
Finally the prime number theorem gives a prime $q\le d-2$ with
$q/d\to1$. Apply the universal upper bound in
\cref{thm:instrument-equivalence}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.86cm,y=.46cm,font=\small]
\draw[->](-.5,0)--(13.25,0)node[right]{$j$};
\foreach \i in {0,...,12}{
  \node at (\i,-.6){\i};
  \fill[resultteal] (\i,1) circle (2pt);
  \ifnum\i<12\draw[resultblue] (\i,1) circle(3pt);\fi}
\draw[resultteal](-.4,1)--(12.3,1);
\draw[resultblue,thick](12,1)--(12,5.33);
\fill[resultblue](12,5.33)circle(2pt);
\node[left] at (-.5,1){$3$};
\node[left] at (-.5,5.33){$16$};
\draw[gray,dashed](-.4,5.33)--(11.9,5.33);
\node[align=left,text=resultblue] at (5.1,3.5)
{$D=\{0,1,3,9\}\subset\mathbb Z/13$\\
$|a^*Z^j u|^2=3+13\,\mathbf1_{j=12}$ for $0\le j<13$};
\node[text=resultteal] at (5.3,1.8){$|b^*Z^j u|^2=3$};
\end{tikzpicture}
\caption{After dividing the two responses by $\lambda^2\rho^{2j}$,
the first twelve agree. The exceptional projection first appears at
length thirteen and the next branch detects it, in dimension five.}
\end{figure}

\subsection{Full depth from separated radii}

In the preceding orbit, all diagonal frequencies coincide. Slightly
separating the radii creates the missing frequencies. To preserve the
effects we must also make the response difference vanish on $I$.
One factor in a Lagrange interpolation formula enforces that condition.

\begin{theorem}\label{thm:interp}
For every $d\ge2$ two binary instruments with common positive-definite
effects and a common aggregate first disagree at length $d^2$.
Each instrument has branch ranks $1+\lfloor d/2\rfloor$ and
$1+\lceil d/2\rceil$. In particular $L_2(2)=4$.
\end{theorem}
\begin{proof}
Let $D=d^2$. Choose $d$ angles $\theta_i$ whose ordered nonzero differences
are distinct modulo $2\pi$. For instance use $2^{-i}$, $1\le i\le d$,
and compare the powers of two in the reduced denominators.
Take $b_i=(1/2+i\epsilon)\exp(\mathrm i\theta_i)$, with $i$ the
integer index and $\epsilon>0$ small. The $D$ products
$z_{ij}=b_i\overline b_j$ are distinct and have modulus less than one.
For $p(t)=\prod_{i,j}(t-z_{ij})$, form the Hermitian matrix
\[
 H_{ji}=\frac{1-z_{ij}}{p'(z_{ij})}.
\]
Conjugate pairs of roots give the Hermitian symmetry. Set
$B=\diag(b_i)$ and take $u,G,A,v,P,X_j$ as in the whitening construction
of \cref{thm:singer}, now in dimension $d$ without adding a coordinate.
In particular $G_{ij}=1/(1-z_{ij})$. Put $K=G^{1/2}HG^{1/2}$.

For any polynomial $f$ of degree at most $D-1$, the sum of
$f(z)/p'(z)$ over the roots is its coefficient of $t^{D-1}$ by
Lagrange interpolation. Taking $f=1$ gives $\Tr K=\Tr(HG)=0$.
Taking $f(t)=t^j(1-t)$ gives
\[
 \Tr(K X_j)=\sum_{i,k}\frac{(1-z_{ik})z_{ik}^j}{p'(z_{ik})}
 =\begin{cases}
 0&0\le j\le D-3,\\
 -1&j=D-2.
 \end{cases}
\]
To count the two signs of $K$, let $\epsilon$ decrease to zero.
The off-diagonal entries of $H$ stay bounded because the nonreal
roots have distinct limits away from the positive real axis.
Each diagonal entry has magnitude tending to infinity, and the signs
alternate, since the nonreal roots contribute positive conjugate
products to $p'$ at the real roots. Thus for small $\epsilon$ the
diagonal entries strictly dominate the sums of the absolute values of
the other entries in their rows. Scaling the off-diagonal entries to
zero preserves nonsingularity. Congruence preserves inertia, so the
positive and negative parts of $K$ have ranks $\lceil d/2\rceil$
and $\lfloor d/2\rfloor$, respectively.

Divide these two parts by their common positive trace. Use the two
resulting states in place of the vector states of \cref{thm:singer},
and interchange them to form the second instrument. Each response
map $X\mapsto\Tr(\rho X)P$ has Kraus rank $\rank\rho$. Its Kraus
matrices in the convention $X\mapsto LXL^*$ have ranges in $\C v$,
so adding the invertible branch term increases this rank by one.
The same induction gives agreement through length $D-1$, while
$T_0^{D-1}(I)$ has coefficient $-2^{-D}$ at $X_{D-2}$.
Prefixing zero detects the difference.
\end{proof}

\section{Coherent interventions and predictions in arbitrary causal contexts}
\label{sec:instrument-control}

A unitary between two uses changes the second-use effect $E_c$ to
$U^*E_cU$. The resulting chronological outcome effect is
\begin{equation}\label{eq:controlled-two-use}
 T_a(U^*E_cU).
\end{equation}
Thus control acts directly on the domain that the first branch is tested
against.

\begin{theorem}\label{thm:instrument-coherent-control}
Let $\Phi$ and $\Psi$ be instruments on the same calibrated carrier.
Suppose some effect $E_c=\Phi_c^*(I)$ is nonscalar. Equality of their
outcome probabilities in all one-use and unitary-controlled two-use
experiments implies $\Phi_a=\Psi_a$ for every $a$.
It is enough to use at most $d^2-1$ suitable unitary controls together
with the one-use marginals.

If all effects are scalar, $E_a=p_aI$, then every outcome record has
probability $\prod_jp_{a_j}$ under arbitrary intermediate trace-preserving
controllers, including adaptive controllers with quantum memory.
Here the recorded outputs are the instrument outcomes alone.
\end{theorem}

\begin{proof}
The unitary conjugates of the nonzero traceless Hermitian matrix
$H=E_c-\Tr(E_c)I/d$ span the traceless Hermitian space.
For an elementary verification, diagonalize $H$. Since two eigenvalues
differ, differences of permutation conjugates produce every diagonal
matrix unit difference. Conjugating such a difference by a real
two-dimensional rotation and by a rotation with an imaginary phase
produces the real and imaginary off-diagonal matrix units. These form
a basis of the traceless Hermitian matrices.
Choose $d^2-1$ conjugates forming a basis there.

Equality of one-use data fixes the common effects. Equality of the
controlled two-use data makes the two adjoint branches agree on
every selected $U^*E_cU$, while their common values at $I$ subtract the
scalar part. They therefore agree on a basis of $M_d$.

For the scalar case, every joint system-memory state $\sigma$ obeys
\[
 \Tr[(\Phi_a\otimes\id)(\sigma)]=p_a\Tr\sigma.
\]
Trace-preserving intermediate operations leave this total trace fixed,
even when selected from the previous outcome record. Induction gives
the asserted product law. No additional terminal measurement of the
postmeasurement state or memory is part of this outcome-record interface.
\end{proof}

\subsection{Control families and singular fibres}
Fix any nonempty family $\mathcal C$ of trace-preserving completely
positive controls on the carrier. At each intervening step one control
may be selected, possibly from the previous outcomes. Only the instrument
outcomes are recorded. No additional system persists between steps.

\begin{theorem}\label{thm:control-family}
Form the real Hermitian spaces
\[
 R_0=\R I,\qquad R_{j+1}=R_j+\spanlin_\R
 \{C^*T_a(X):C\in\mathcal C,\ a\in\mathcal B,\ X\in R_j\}.
\]
At the first equality $R_{l+1}=R_l=R$, all controlled laws are
equivalent to the branch restrictions $T_a|_R$. Tests through $l+1$
uses suffice, with $l+1\le d^2$. At most $\dim R-1$ distinct
controls suffice to give the full equivalence fibre.

In Choi coordinates impose these restrictions and any fixed aggregate
as linear equalities $\mathcal L(J)=b_0$. Choose a feasible tuple
$J^\circ$ maximizing the sum of the ranks of its blocks, and let $P_a$
project onto each block support. The real affine dimension of the
entire feasible fibre, including at singular data, is
\[
 \sum_a(\rank P_a)^2-
 \rank_{\R}\big(\mathcal L|_{\oplus_a P_a\Herm_{d^2}P_a}\big).
\]
For any feasible tuple the same expression with its own supports
gives the dimension of its minimal face in the fibre.
\end{theorem}
\begin{proof}
Each $R_j$ is spanned by $I$ and the effects of future words of length
at most $j$ preceded by one allowed control. Applying $T_a$ places
the first outcome in front of such a word. Calibrated agreement fixes
these effects, so the prefix argument of \cref{thm:instrument-equivalence}
applies. An adaptive path fixes an ordinary control list on that path.
Selecting independent new vectors in increasing length, each as a
single $C^*T_a$ applied to a previously selected vector, uses at most
one new control per vector. All longer tests on that subfamily then
recover the same restrictions.

For the dimension formula the support of a sum of positive matrices
is the sum of their supports. Averaging $J^\circ$ with another feasible
point shows that all feasible blocks are supported in the chosen
corners. Every Hermitian kernel direction supported there is feasible
in both signs for sufficiently small norm, by strict positivity within
each support. This proves the dimension formula. The same support
restriction at an arbitrary tuple defines a face containing that tuple
in its relative interior, proving the final claim.
\end{proof}
For two uses the test space is $R_1$. At interior data and $b\ge2$
it must equal $\Herm_d$ for identification, even with fixed aggregate,
since opposite perturbations annihilating $R_1$ otherwise survive.
For binary nonscalar effects each specified control contributes at most
one new direction modulo $I$. Hence the $d^2-1$ settings in
\cref{thm:instrument-coherent-control} are necessary in this worst case.
The count refers to a fixed family of settings. It does not count
adaptive outcomes as additional measurements of the controller.

Once the whole instrument is recovered, its branches can be inserted into
any finite causal experiment. A quantitative version requires the
conditioning of the observable basis, which can deteriorate near a
lower-rank observation locus.

\begin{theorem}\label{thm:instrument-stability}
Suppose $\mathcal O=M_d$. Choose a Hermitian basis
$F_j=E_{w_j}$ of reference word effects, with $|w_j|\le\ell$, and let
$D_j\in\Herm_d$ be its trace-dual basis:
\[
 \Tr(D_jF_k)=\delta_{jk},\qquad
 A_{\mathcal F}=\sum_{j=1}^{d^2}\norm{D_j}_1.
\]
Let $\Psi$ be any instrument on the same carrier. Assume that, for
every density matrix, its probabilities differ from those of $\Phi$ by
at most $\eta$ for the words $w_j$ and $aw_j$, for all $a,j$.
Then
\begin{equation}\label{eq:instrument-diamond-bound}
 \norm{\mathfrak I_\Psi-\mathfrak I_\Phi}_\diamond
 \le 2b\eta A_{\mathcal F},\qquad
 \mathfrak I_\Phi(\rho)=\bigoplus_a\Phi_a(\rho).
\end{equation}
Consequently every $N$-use adaptive experiment, with arbitrary ancillary
memory, intermediate channels and a final measurement, has output
total-variation distance at most
\begin{equation}\label{eq:instrument-causal-bound}
 \min\{1,Nb\eta A_{\mathcal F}\}.
\end{equation}
\end{theorem}

\begin{proof}
Let $G_w$ be the word effects of $\Psi$ and $S_a=\Psi_a^*$.
The hypothesis over all states is equivalent to operator-norm error at
most $\eta$ for each tested Hermitian effect. Because $S_a$ is CP and
subunital, $\norm{S_a}_{\cb}=\norm{S_a(I)}\le1$. Therefore
\[
 \norm{(S_a-T_a)F_j}_\infty
 \le\norm{S_a(F_j-G_{w_j})}_\infty+
       \norm{G_{aw_j}-E_{aw_j}}_\infty\le2\eta.
\]
The expansion $X=\sum_j\Tr(D_jX)F_j$ and the equality between the norm
and cb norm of a scalar functional give
\[
 \norm{S_a-T_a}_{\cb}
 \le\sum_j\norm{D_j}_1\norm{(S_a-T_a)F_j}_\infty
 \le2\eta A_{\mathcal F}.
\]
The adjoint of the instrument channel is the sum of these branches on
the direct-sum algebra. Summing the branch cb bounds and using trace
duality proves \eqref{eq:instrument-diamond-bound}.
Replace the instrument one use at a time in an adaptive experiment.
Every intervening channel, including its memory and classical record,
contracts trace distance. The standard hybrid argument gives at most
$N/2$ times the instrument diamond distance, which proves
\eqref{eq:instrument-causal-bound}.
\end{proof}

For a finite spanning menu $\rho_i$ choose $d^2$ independent states
and Hermitian trace-duals $H_i$. If each measured probability has
error at most $\epsilon$ on this menu, the expansion of the effect
difference $Z=\sum_i\Tr(\rho_i Z)H_i$ permits the choice
$\eta=\epsilon\sum_i\|H_i\|_\infty$ in the theorem.

The causal scope can also be read from the positive Choi maps.
For two uses, put the ports in order
$(\mathrm{out}_2,\mathrm{in}_2,\mathrm{out}_1,\mathrm{in}_1)$ and use
output-first Choi matrices in the next display. The branch $ab$ of a
repeated instrument has process matrix
\begin{equation}\label{eq:instrument-comb}
 R_{ba}=J_b\otimes J_a,\qquad
 R=\sum_{a,b}R_{ba}=J\otimes J,\qquad J=\sum_aJ_a.
\end{equation}
These positive matrices satisfy
\[
 \Tr_{\mathrm{out}_2}R=I_{\mathrm{in}_2}\otimes J,
 \qquad \Tr_{\mathrm{out}_1}J=I_{\mathrm{in}_1}.
\]
The same equations characterize the whole two-round process cone, which
also contains processes with additional internal memory
\cite[Theorem~5]{ChiribellaDArianoPerinotti}. Contracting the middle ports
with an intermediate channel gives the usual link product, including its
declared input transpose. For the product source
\eqref{eq:instrument-comb}, this contraction is
$\Phi_b\circ\mathcal C\circ\Phi_a$.
Thus branch equality from \cref{thm:instrument-coherent-control} fixes
every such positive contraction and every longer causal composition.
The finite word bounds apply to repeated instruments on the specified
carrier; the full causal process cone retains its separate memory
parameters.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{instrument-observation-fibre.pdf}
\caption{The complete observation fibre and its causal interpretation.
The left panel shows the linear information fixed by all passive outcome
words: each adjoint branch is fixed on $\mathcal O$, and an aggregate
constraint adds the diagonal $M_d$ to the observed direct-sum system.
The remaining Choi variables form the spectrahedron
\eqref{eq:instrument-equivalence-fibre}. The right panel shows how a
nonscalar second-use effect, conjugated by calibrated controls, spans
the whole input of each first-use adjoint branch. This recovers the
outcome-resolved channel, whose diamond distance bounds every later
adaptive causal context by \eqref{eq:instrument-causal-bound}.}
\label{fig:instrument-observation-fibre}
\end{figure}

\section{The full two-projection decomposition}\label{sec:decomposition}

We first construct the principal-angle blocks. On $\ran P$, the
self-adjoint operator $PQP$ is a positive contraction. Its eigenspaces
at $1$ and $0$ are $\mathcal H_{11}$ and $\mathcal H_{10}$.
For an orthonormal eigenbasis $e_\ell$ with eigenvalue
$\lambda\in(0,1)$, define
\[
 f_\ell=\frac{(I-P)Qe_\ell}{\sqrt{\lambda(1-\lambda)}}.
\]
The identity $Q^2=Q$ shows that these vectors are orthonormal,
orthogonal for different eigenvalues, and satisfy
\[
 Qe_\ell=\lambda e_\ell+c_\lambda f_\ell,\qquad
 Qf_\ell=c_\lambda e_\ell+(1-\lambda)f_\ell,\qquad
 c_\lambda=\sqrt{\lambda(1-\lambda)}.
\]
The orthogonal complement of the paired generic subspaces is invariant
under both projections. Its remaining part in $\ker P$ splits into
$\mathcal H_{01}$ and $\mathcal H_{00}$. We obtain
\begin{equation}\label{eq:halmos}
 \C^d=
 \bigoplus_{a,b\in\{0,1\}}\mathcal H_{ab}
 \ \oplus\ \bigoplus_j(\C^2\otimes\C^{m_j}),
\end{equation}
where on the $j$th generic block
\begin{equation}\label{eq:generic-block}
 P_j=\begin{pmatrix}1&0\\0&0\end{pmatrix}\otimes I_{m_j},
 \qquad
 Q_j=\begin{pmatrix}\lambda_j&c_j\\c_j&1-\lambda_j\end{pmatrix}
                         \otimes I_{m_j}.
\end{equation}
This derivation also shows that the list includes every endpoint sector.

\begin{lemma}\label{lem:anticommutant}
With $U=2P-I$ and $V=2Q-I$, the space in
\eqref{eq:blind-intro} has the orthogonal decomposition
\begin{equation}\label{eq:blind-blocks}
 \Kblind=
 \bigoplus_j\bigl(\sigma_y\otimes\Herm_{m_j}\bigr)
 \ \oplus\ \Kblind_{\rm end},
 \qquad
 \sigma_y=\begin{pmatrix}0&-i\\i&0\end{pmatrix}.
\end{equation}
The endpoint part consists of arbitrary Hermitian off-diagonal blocks
joining the two pairs of sectors in \cref{tab:blind}.
\end{lemma}

\begin{proof}
The trace-orthogonal projection onto $\A$ is the pinching
\[
 \mathcal E_P(H)=PHP+P^\perp HP^\perp
              =\tfrac12(H+UHU).
\]
Thus $H\perp\A_{\rm sa}$ if and only if $UH+HU=0$. The same statement
holds for $\B$ and $V$, proving \eqref{eq:blind-intro}.

Both anticommutations imply $HUV=UVH$. The spectrum of $UV$ on a
generic block is
\[
 2\lambda_j-1\ \pm\ 2ic_j.
\]
Different $\lambda_j$ give disjoint conjugate pairs, while endpoint
sectors have eigenvalues $1$ or $-1$. The commutation therefore
separates the generic sectors and the two endpoint spectral sectors.
Within a generic block, anticommutation with $U$ forces
$H=\left(\begin{smallmatrix}0&Z\\Z^*&0\end{smallmatrix}\right)$.
Anticommutation with $V$ then gives $Z+Z^*=0$. Writing
$Z=-iR$, $R=R^*$, gives $\sigma_y\otimes R$.

On an endpoint block, $U$ and $V$ are scalar signs. A matrix entry of
$H$ can survive only when both signs change between its two sectors.
These are the pairs $00\leftrightarrow11$ and
$01\leftrightarrow10$. A complex rectangular block of size $a\times b$
and its adjoint have real dimension $2ab$. This proves both the
decomposition and \eqref{eq:blind-dimension}.
\end{proof}

\begin{corollary}\label{cor:rankone-source}
Under the rank-one assumptions of \cref{thm:rankone-intro},
there is one generic block with multiplicity one,
$n_{01}=k-1$, $n_{00}=d-k-1$ and $n_{10}=n_{11}=0$.
Consequently
\[
 \A\cap\B\cong\C\oplus M_{k-1}\oplus M_{d-k-1},\qquad
 \Sop=C^\perp,\quad C=i[P,Q],
\]
where a zero-sized matrix summand is omitted. The two nonzero eigenvalues
of $C$ are $c,-c$, so
\begin{equation}\label{eq:Cnorms}
 \Tr(C^2)=2c^2,\qquad \norm C_1=2c.
\end{equation}
At $\lambda=0$ the blind space has dimension $2k$; at $\lambda=1$ it
has dimension $2(d-k)$.
\end{corollary}

\begin{proof}
Since $\ran P$ is one-dimensional and $\lambda\in(0,1)$, it belongs
entirely to one generic block. All other vectors lie in $\ker P$,
with the stated $Q$ ranks. On the active plane the algebra generated
by $P,Q$ is $M_2$, so their common commutant is scalar there and arbitrary
on each spectator sector. The preceding lemma gives a one-dimensional
blind space. The nonzero rank-two Hermitian matrix $C=i[P,Q]$
is orthogonal to both commutants by cyclicity of trace, proving
$\Sop=C^\perp$. Direct calculation in \eqref{eq:generic-block}
gives \eqref{eq:Cnorms}. At each endpoint use
\eqref{eq:blind-dimension}: respectively
$n_{10}=1,n_{01}=k$, or $n_{11}=1,n_{00}=d-k$.
\end{proof}

\section{All sequential observations and one coherent phase}
\label{sec:sequential}

\begin{proof}[Proof of \cref{thm:observations}]
For every Hermitian $X$, the matrices $PXP$ and $P^\perp XP^\perp$
belong to $\A$, and the two $Q$ branches belong to $\B$.
In particular, $\Sop_{\rm sa}$ is invariant under every allowed
Heisenberg branch. Backward induction through a finite adaptive
decision tree places each terminal outcome effect in $\Sop_{\rm sa}$.
Summing branches or using classical randomization preserves that
inclusion. The depth-zero effects already span $\Sop_{\rm sa}$,
so the observable span is that space.
The blind-space formula and dimension follow from
\cref{lem:anticommutant}.

For $H\in\Kblind$, anticommutation with $U=2P-I$ gives
\begin{equation}\label{eq:phase-on-blind}
 U_\theta H U_\theta^*=\cos\theta\,H+i\sin\theta\,UH.
\end{equation}
The condition $H\perp U_\theta^*\B U_\theta$ is that this matrix
anticommute with $V=2Q-I$. Since $VH+HV=0$, the remaining equation is
\[
 i\sin\theta\,(VU-UV)H=0.
\]
For nonzero sine, this is equivalent to $[P,Q]H=0$.
The commutator is invertible on every generic two-dimensional factor
and vanishes on all endpoint sectors. Hence only
$\Kblind_{\rm end}$ survives.

Every selective $P$ or $Q$ branch annihilates
$\Kblind_{\rm end}$. Every phase conjugation by $P$ or $Q$ preserves it,
because those projections are scalar on each of its endpoint sectors.
The Hilbert--Schmidt adjoints of all these operations therefore preserve
$\Kblind_{\rm end}^\perp=\Sop_{\theta,\rm sa}$.
Another backward induction proves that no finite composition adds a
direction outside this space. One fixed nontrivial phase layer already
attains it, which also proves the fixed-phase assertion.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=.84\textwidth]{phase-geometry.pdf}
\caption{One generic two-dimensional block in Pauli coordinates at
$\lambda=9/25$. Left: the static traceless observations span the
$xz$ plane, whose orthogonal direction is $\sigma_y$. Right: the
orbit of $Q_\theta$ in the horizontal plane $z=-7/25$.
A quarter-turn $P$ phase takes $Q$ to a readout with a nonzero
$\sigma_y$ coordinate. Identity components are suppressed.
Repeated-angle blocks tensor this calculation with $\Herm_m$.}
\label{fig:phase}
\end{figure}

\subsection{The singular values}

\begin{proposition}\label{prop:phase-singular}
Let $\mathcal E_Q$ be Hilbert--Schmidt pinching onto $\B$.
On the generic part of $\Kblind$, the nonzero singular values of
\[
 L_\theta=\mathcal E_Q\circ\Ad(U_\theta)
\]
are
\begin{equation}\label{eq:phase-singular}
 2\sqrt{\lambda_j(1-\lambda_j)}\,|\sin\theta|,
 \qquad\text{with multiplicity }m_j^2.
\end{equation}
The endpoint part is in its kernel.
\end{proposition}

\begin{proof}
On a generic block, phase conjugation rotates $\sigma_y$ into
$\cos\theta\,\sigma_y+\sin\theta\,\sigma_x$, with a sign depending
only on the chosen convention for $\sigma_y$. Pinching kills the
$\sigma_y$ part and sends $\sigma_x$ to
$2c_j(2q_j-I_2)$, where $Q_j=q_j\otimes I_{m_j}$. Thus
\[
 L_\theta(\sigma_y\otimes R)
   =\pm2c_j\sin\theta\,(2q_j-I_2)\otimes R.
\]
Both two-dimensional factors have Hilbert--Schmidt norm $\sqrt2$.
The sector decomposition is orthogonal, which proves every stated
singular value and multiplicity. Endpoint cross corners remain
orthogonal to $\B$ after phase conjugation.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{phase-conditioning.pdf}
\caption{Conditioning of one generic block.
The largest singular value available from the phase setting is one,
at $\lambda=1/2$ and $\theta=\pi/2$ modulo $\pi$.
The singular value vanishes at commuting endpoints and at phases
with zero sine. For rank-one channel calibration, the diamond-norm
conversion factor is twice the reciprocal of this singular value.}
\label{fig:conditioning}
\end{figure}

\subsection{Ancillas and the operation set}

Every algebraic identity above tensors with the identity on an
untouched ancillary matrix algebra. For example, equality of two maps
on $\Sop$ implies equality of their amplifications on
$M_n(\Sop)$ for every $n$. The sequential invariant-space proof applies
when the controls act on the original carrier and the ancilla is idle.
An interaction between carrier and ancilla constitutes an additional
operation and can change the observable space.

Likewise, fixing a full quantum instrument fixes every word constructed
from its branches: each word map is a composition of already fixed maps,
and each adaptive event is a sum of such compositions. Fixing only the
effects and the sum of the branch maps specifies less data, because it
does not determine the branch state updates. These assertions use the
specified branch maps and do not identify an instrument outcome with a
freely selectable unitary gate.

\section{Positive cones and the sharp extension level}
\label{sec:cone}

We now work with any nonzero traceless rank-two Hermitian matrix
$C\in M_d$. A unitary change of input coordinates and a nonzero real
rescaling put it in the form
\[
 C=\diag(1,-1,0,\ldots,0),\qquad
 \Sop_C=\{X:\Tr(CX)=0\}.
\]
For $\tau\in\T$, let $V_\tau:\C^{d-1}\to\C^d$ be the isometry with
first column $(e_1+\tau e_2)/\sqrt2$ and remaining columns
$e_3,\ldots,e_d$. Since $V_\tau^*CV_\tau=0$, the entire corner
$V_\tau M_{d-1}V_\tau^*$ lies in $\Sop_C$.

Display matrix levels in system-first order $\C^d\otimes\C^n$.
The positive cone of $M_n(\Sop_C)$ then consists of positive block
matrices satisfying $Y_{11}=Y_{22}$.

\begin{proposition}\label{prop:cone}
Every such $Y$ of rank $r$ is a sum of $r$ constrained rank-one
matrices:
\begin{equation}\label{eq:equal-gram}
 Y=\sum_{\ell=1}^r z_\ell z_\ell^*,\qquad
 z_\ell=(u_\ell,\tau_\ell u_\ell,w_\ell)^{\mathsf T},
 \quad |\tau_\ell|=1.
\end{equation}
Each summand lies in an amplification of a corner
$V_{\tau_\ell}M_{d-1}V_{\tau_\ell}^*$ and has Schmidt rank at most
$\min(n,d-1)$. The number $r$ of rank-one summands is optimal.
\end{proposition}

\begin{proof}
Choose a thin Gram factorization $Y=GG^*$ with $r$ independent
columns. Its first two block rows $G_1,G_2\in M_{n,r}$ satisfy
$G_1G_1^*=G_2G_2^*$. Singular value decomposition gives
$G_2=G_1W$ for a unitary $W\in M_r$: extend the isometry on the common
row support to the entire factor space. Diagonalize
$W=Z\diag(\tau_1,\ldots,\tau_r)Z^*$. The columns of $GZ$ have the form
in \eqref{eq:equal-gram}; the remaining block rows are unrestricted.
The first two rows of each column are proportional, so its Schmidt
rank is at most $d-1$. The Gram factor has independent nonzero columns,
and a sum of fewer than $r$ rank-one matrices cannot have rank $r$.
\end{proof}

\begin{theorem}\label{thm:threshold}
For a Hermiticity-preserving map $\phi:\Sop_C\to M_m$, the following
are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\phi$ has a CP extension to $M_d$;
\item $\phi$ is CP;
\item $X\mapsto\phi(V_\tau XV_\tau^*)$ is CP on $M_{d-1}$ for every
      $\tau\in\T$;
\item $\phi$ is $\min(m,d-1)$-positive.
\end{enumerate}
If $\phi$ is unital, every CP extension is unital.
When $\ell=\min(m,d-1)\ge2$, there is a unital
$(\ell-1)$-positive map on $\Sop_C$ with no CP extension.
\end{theorem}

\begin{proof}
A CP extension implies complete positivity, which is preserved by
the corner inclusions. Conversely, apply the CP corner restrictions
to the decomposition in \cref{prop:cone}, at an arbitrary matrix level.
Every summand has a positive image, so $\phi$ is CP.
Arveson's theorem then gives an ambient extension \cite{Arveson,HJRW}.
Its value at $I_d$ is already prescribed.

A $(d-1)$-positive map has CP corner restrictions by the usual
matrix-domain criterion. Independently, an $m$-positive map into
$M_m$ is CP: a positivity test vector at any amplification has Schmidt
rank at most $m$, so compression of the ancillary factor reduces
that test to level $m$. This proves the asserted equivalence.

For sharpness, choose an isometry $V:\C^\ell\to\C^d$ with
$V^*CV=0$ and consider the reduction map
\[
 R_\ell(X)=\frac{(\ell-1)\Tr(X)I_\ell-X}{\ell(\ell-1)-1}.
\]
Its unnormalized Choi numerator is
$(\ell-1)I-\Omega_\ell\Omega_\ell^*$, where
$\Omega_\ell=\sum_{j=1}^\ell e_j\otimes e_j$.
For a vector $v$ of Schmidt rank at most $\ell-1$,
$|\ip{\Omega_\ell}v|^2\le(\ell-1)\norm v^2$, so this Choi matrix
is $(\ell-1)$-block positive. The same quadratic form is negative
on $\Omega_\ell$. Hence $R_\ell$ is unital,
$(\ell-1)$-positive and not CP. The map
\[
 \phi(X)=R_\ell(V^*XV)\oplus\frac{\Tr(X)}d I_{m-\ell}
\]
has the required properties. Its first output block on the corner
$VM_\ell V^*$ is $R_\ell$, which excludes complete positivity.
\end{proof}

In the rank-one projection setting, two UCP maps on $\A$ and $\B$
that agree on $\A\cap\B$ glue uniquely to a unital
Hermiticity-preserving map on $\Sop$. By \cref{cor:rankone-source},
the preceding theorem applies. Separate complete positivity and
agreement ensure well-defined local data; positivity on the whole
sum is the additional compatibility requirement.

\section{The complete positive extension fibre}\label{sec:completion}

Use the standard input-first Choi convention
\[
 J(\Phi)=\sum_{a,b=1}^d E_{ab}\otimes\Phi(E_{ab}).
\]
Any Hermiticity-preserving extension of $\phi:\Sop_C\to M_m$ has a
Hermitian Choi matrix. Two such extensions differ by
$X\mapsto\Tr(CX)K$, with $K\in\Herm_m$. Consequently the full
Hermitian fibre has the form
\begin{equation}\label{eq:choi-fibre}
 J(K)=
 \begin{pmatrix}
 A+K&B&X\\
 B^*&D-K&Y\\
 X^*&Y^*&F
 \end{pmatrix},
 \qquad K=K^*\in M_m.
\end{equation}
Here $A,D\in\Herm_m$, $B\in M_m$, and
$F\in\Herm_{(d-2)m}$. At $d=2$ the final block is empty.
All Hermitian choices of the unobserved coordinate are included.
The positive extension fibre is $\{K:J(K)\ge0\}$.
The sum of the first two diagonal blocks is fixed, while $K$ redistributes
that sum. Eliminating the spectator block $F$ therefore leaves a
positive $2\times2$ block with fixed diagonal sum. Ando's theorem
resolves this remaining constraint, including when that sum is singular.

\begin{theorem}\label{thm:completion}
A positive completion of \eqref{eq:choi-fibre} exists if and only if
\begin{equation}\label{eq:Fsupport}
 F\ge0,\qquad
 \begin{pmatrix}X\\Y\end{pmatrix}(I-F^\dagger F)=0,
\end{equation}
and the following conditions hold. Define
\begin{align}
 \widehat A&=A-XF^\dagger X^*,&
 \widehat D&=D-YF^\dagger Y^*,\nonumber\\
 \widehat B&=B-XF^\dagger Y^*,&
 S&=\widehat A+\widehat D.\label{eq:hats}
\end{align}
Then require
\begin{equation}\label{eq:Ando-condition}
 S\ge0,\qquad \widehat B=P_S\widehat B P_S,\qquad
 w(T)\le\tfrac12,\qquad
 T=\left.S^{\dagger/2}\widehat B S^{\dagger/2}\right|_{\ran S},
\end{equation}
where $P_S$ projects onto $\ran S$ and
$w(T)=\sup_{\norm v=1}|v^*Tv|$ is the numerical radius.
On zero-dimensional support, $w(T)$ is zero, so $S=0$ requires
$\widehat B=0$.

Every completion, and only a completion, is obtained by choosing
$E\in\Herm(\ran S)$ such that
\begin{equation}\label{eq:Ando-fibre}
 \begin{pmatrix}E&T\\T^*&I-E\end{pmatrix}\ge0
\end{equation}
and setting
\begin{equation}\label{eq:recover-K}
 K=S^{1/2}ES^{1/2}-\widehat A.
\end{equation}
The matrices $F^\dagger$ and $S^{\dagger/2}$ are Moore--Penrose
inverses on their stated supports. These conditions include every
singular case.
\end{theorem}

\begin{proof}
For a positive semidefinite block $F$, the generalized Schur complement
says that a Hermitian matrix
$\left(\begin{smallmatrix}G&Z\\Z^*&F\end{smallmatrix}\right)$ is
positive if and only if $Z(I-F^\dagger F)=0$ and
$G-ZF^\dagger Z^*\ge0$. Necessity of the support condition follows
by testing vectors with a component in $\ker F$ and varying the
other component. Under that condition, a triangular congruence factors
the matrix into $G-ZF^\dagger Z^*$ and $F$, proving sufficiency.
Apply this statement to \eqref{eq:choi-fibre}. It gives
\eqref{eq:Fsupport} and the reduced problem
\[
 \begin{pmatrix}\widehat A+K&\widehat B\\
                 \widehat B^*&\widehat D-K\end{pmatrix}\ge0.
\]
Let $Z=\widehat A+K$. The two positive diagonal blocks sum to $S$,
so $0\le Z\le S$. Positivity forces the two off-diagonal supports
to lie in $\ran S$. Compress to that support and apply congruence
by $S^{\dagger/2}\oplus S^{\dagger/2}$. The problem is
\eqref{eq:Ando-fibre}.

Ando's factorization theorem says that $w(T)\le1/2$ precisely when
there is a positive contraction $E$ and a contraction $B_0$ with
$T=E^{1/2}B_0(I-E)^{1/2}$ \cite[Theorem~1]{Ando}, obtained by applying
his theorem to $2T$. The usual positive block factorization makes
this equivalent to \eqref{eq:Ando-fibre}. Every such $E$ gives
\eqref{eq:recover-K}, and every original completion determines
one $E$ on the support. No inverse is taken on a null space.
\end{proof}

There is an equivalent polynomial reconstruction. The condition
\eqref{eq:Ando-condition} is equivalent to
\[
 S+\tau\widehat B+\bar\tau\widehat B^*\ge0
 \quad\text{for every }\tau\in\T.
\]
The degree-one matrix Fej\'er--Riesz theorem
\cite[Theorem~2.1]{DritschelRovnyak} gives a factorization
\[
 S+\tau\widehat B+\bar\tau\widehat B^*
       =(L_0+\tau L_1)^*(L_0+\tau L_1).
\]
Matching coefficients gives $L_0^*L_1=\widehat B$ and
$L_0^*L_0+L_1^*L_1=S$, so
$K=L_0^*L_0-\widehat A$ is a completion.
Conversely a Gram factor of the positive $2\times2$ block of any
completion yields such a factorization.

\subsection{Extremal completions and the least number of Kraus operators}
The extremal Schur complement construction for operator Fej\'er--Riesz
factorization \cite{DritschelRovnyak} gives an intrinsic rank test for
the extension fibre, including singular spectator blocks.

\begin{theorem}\label{thm:minrank}
Assume \eqref{eq:Fsupport} and \eqref{eq:Ando-condition}.
On $\ran S$ start with $E_0=I$ and set
\[
 E_{j+1}=I-T^*E_j^\dagger T .
\]
This sequence decreases to the greatest feasible $E_+$ of
\eqref{eq:Ando-fibre}. Applying the same construction to $T^*$ gives
the least element $E_-=I-E_+(T^*)$. The extension is unique if and
only if $E_-=E_+$. Its minimum possible Choi rank is
\[
 \rank F+\max_{|z|=1}\rank(S+z\widehat B+\bar z\widehat B^*).
\]
Both endpoint completions attain the minimum.
\end{theorem}
\begin{proof}
Every feasible $E$ dominates zero and satisfies
$\ran T\subseteq\ran E$ and $I-E\succeq T^*E^\dagger T$.
For any $H\succeq E$, the form $T^*H^\dagger T$ decreases as
$H$ increases. Indeed its value at $v$ is the supremum over $w$
of $2\operatorname{Re}\langle w,Tv\rangle-\langle w,Hw\rangle$.
Induction gives monotone decrease and domination of every feasible
$E$. The same supremum formula passes to the decreasing limit by
interchanging suprema. The limiting support contains $\ran T$
because the limit dominates a feasible $E$. Thus
$I-E_+=T^*E_+^\dagger T$, giving feasibility and maximality.
Swapping the two diagonal blocks proves the least-element assertion.

The normalized block at $E_+$ is the Gram matrix of
$X=E_+^{1/2}$ and $Y=E_+^{\dagger/2}T$, with codomain $\ran E_+$.
It has rank $\rank E_+$. The polynomial $X+zY$ has full row rank
at zero and hence away from finitely many points. On the unit circle
its Gram matrix is $I+zT+\bar z T^*$. Any completion has rank at
least its maximum rank since each value is a compression by the
column $(I,zI)^t$. Reversing the blocks gives the same maximum.
Congruence on the support of $S$ preserves ranks and elimination of
$F$ adds $\rank F$. If $S=0$ the normalized block is absent, and
the same formula holds.
\end{proof}

\section{Strict certificates and idle ancillary systems}
\label{sec:certificates}

\begin{theorem}\label{thm:dual}
The fibre \eqref{eq:choi-fibre} is empty if and only if there exist
$\tau\in\T$, $u\in\C^m$ and $w\in\C^{(d-2)m}$ such that
\begin{equation}\label{eq:pure-witness}
 z=(u,\tau u,w)^{\mathsf T},\qquad z^*J(0)z<0.
\end{equation}
This same strict inequality holds for every $J(K)$.
The rank-one positive matrix $zz^*$ is a dual certificate of
infeasibility and has Schmidt rank at most $\min(m,d-1)$.
\end{theorem}

\begin{proof}
Every completion direction is $\diag(K,-K,0)$, and
\[
 z^*\diag(K,-K,0)z=u^*Ku-(\tau u)^*K(\tau u)=0.
\]
Thus \eqref{eq:pure-witness} excludes every positive completion.
For the converse, direct compression gives
\begin{equation}\label{eq:phase-compression}
 z^*J(0)z=
 \begin{pmatrix}u\\w\end{pmatrix}^*
 M_\tau
 \begin{pmatrix}u\\w\end{pmatrix},\qquad
 M_\tau=
 \begin{pmatrix}
 A+D+\tau B+\bar\tau B^*&X+\bar\tau Y\\
 X^*+\tau Y^*&F
 \end{pmatrix}.
\end{equation}
Suppose all $M_\tau$ are positive. Then $F\ge0$.
The support condition for each $M_\tau$, using $\tau=1,-1$,
implies both $X(I-F^\dagger F)=0$ and
$Y(I-F^\dagger F)=0$.
Their Schur complements are
$S+\tau\widehat B+\bar\tau\widehat B^*$.
Positivity for every phase implies \eqref{eq:Ando-condition}.
To see the support implication explicitly, phase averaging gives
$S\ge0$. If $v\in\ker S$, positivity and zero expectation imply
$(\tau\widehat B+\bar\tau\widehat B^*)v=0$ for every phase.
Using phases $1$ and $i$ gives
$\widehat Bv=\widehat B^*v=0$.
On $\ran S$, positivity is
$I+\tau T+\bar\tau T^*\ge0$ for every phase, which is
$2w(T)\le1$. The completion theorem now gives a positive
completion. Its contrapositive gives a negative vector of some
$M_\tau$, hence the required $z$. The proportional first two
input rows give the Schmidt-rank bound.
\end{proof}

The proof also constructs witnesses for singular failures.
If $F$ has a negative vector, take $u=0$. If $F\ge0$ but
\eqref{eq:Fsupport} fails, choose $v\in\ker F$ with $Xv\ne0$ or
$Yv\ne0$. One of $\tau=1,-1$ makes
$(X+\bar\tau Y)v\ne0$. A suitable vector $(u,tv)$ then has
negative quadratic value in \eqref{eq:phase-compression} for a
sufficiently large signed real $t$.
When the support condition holds, a negative vector $u$ of
$S+\tau\widehat B+\bar\tau\widehat B^*$ lifts through
\[
 w=-F^\dagger(X^*+\tau Y^*)u.
\]
Thus strict separation does not require an interior feasible point.

\begin{theorem}\label{thm:idle}
Let $\phi:\Sop_C\to M_m$ be unital. For each $n\ge1$, tensoring with
$\id_{M_n}$ is a bijection between its UCP extensions to $M_d$ and
the UCP extensions of
\[
 \phi\otimes\id_{M_n}:\Sop_C\otimes M_n\longrightarrow M_m\otimes M_n
\]
to $M_d\otimes M_n$.
Every amplified extension has the form $\Phi\otimes\id_{M_n}$.
\end{theorem}

\begin{proof}
Let $\Psi$ be an amplified UCP extension. Since $I_d\in\Sop_C$,
\[
 \Psi(I_d\otimes B)=I_m\otimes B,\qquad B\in M_n.
\]
The full matrix subalgebra $I_d\otimes M_n$ lies in the
multiplicative domain of $\Psi$. Therefore $\Psi(X\otimes I_n)$
commutes with every $I_m\otimes B$, and so equals
$\Phi(X)\otimes I_n$ for a UCP map $\Phi:M_d\to M_m$.
Bimodularity gives
$\Psi(X\otimes B)=\Phi(X)\otimes B$.
The restriction implies $\Phi|_{\Sop_C}=\phi$, and the converse
tensoring construction is immediate. The argument also covers an
empty extension set.
\end{proof}

\section{Incompatible local data and the repair threshold}
\label{sec:repair}

We give local UCP data that agree on the common algebra but fail the
ambient completion criterion. The calculation quantifies their repair.

\Needspace{18\baselineskip}
\begin{proposition}\label{prop:repair}
Under the rank-one assumptions of \cref{thm:rankone-intro}, there
exist states on $\A$ and $\B$ agreeing on $\A\cap\B$ whose combined
data have a Hermitian trace-one representative
\begin{equation}\label{eq:state-representative}
 R_0=
 \begin{pmatrix}
 1&\frac12\sqrt{(1-\lambda)/\lambda}\\
 \frac12\sqrt{(1-\lambda)/\lambda}&0
 \end{pmatrix}\oplus0_{d-2}
\end{equation}
on the active plane and its spectators.
Among all Hermitian representatives of these data, the largest
possible least eigenvalue is $-\delta_*$, where
\begin{equation}\label{eq:defect}
 \delta_*=\frac{\lambda^{-1/2}-1}{2}.
\end{equation}
Mix both local states with the maximally mixed state by weight
$t\in[0,1]$. The mixed data admit a positive extension if and only if
\begin{equation}\label{eq:repair}
 t\ge\frac{d\delta_*}{1+d\delta_*}.
\end{equation}
For $d=2$, the threshold is $1-\sqrt\lambda$.
\end{proposition}

\begin{proof}
Choose the active basis so that $P=e_1e_1^*$ and
$Q$ on that plane projects onto
$q=\sqrt\lambda\,e_1+\sqrt{1-\lambda}\,e_2$.
On $\A$ use the vector state at $e_1$, and on $\B$ use the
vector state at $q$. Both give zero weight to the spectator sectors.
Their restrictions to the common algebra agree because its active
part is scalar. The first state forces the diagonal entries $(1,0)$.
The second requires $q^*R_0q=1$ and expectation zero on its orthogonal
active vector. These identities give precisely
\eqref{eq:state-representative}.

The only unobserved Hermitian direction is $C=i[P,Q]$, so a
representative can change only the imaginary part of the active
off-diagonal entry. Its magnitude is minimized at $R_0$.
The two active eigenvalues of $R_0$ are
$(1+\lambda^{-1/2})/2$ and $(1-\lambda^{-1/2})/2$.
Increasing that off-diagonal magnitude decreases the least eigenvalue,
proving \eqref{eq:defect}.

After mixing, every representative has the fixed real off-diagonal
part of $(1-t)R_0+tI_d/d$. The same argument minimizes its defect
at zero imaginary part. Its least eigenvalue is
$-(1-t)\delta_*+t/d$, and its spectator eigenvalues are $t/d$.
Nonnegativity is equivalent to \eqref{eq:repair}.
\end{proof}

\begin{corollary}\label{cor:rational-repair}
Let $d=4$, $m=2$, and
\[
 P=E_{00},\qquad
 W_0=\begin{pmatrix}
 3/5&0&-4/5&0\\0&1&0&0\\4/5&0&3/5&0\\0&0&0&1
 \end{pmatrix},\qquad
 Q=W_0\diag(1,1,0,0)W_0^*.
\]
Then $\lambda=9/25$. In output-first Choi order, set
\begin{equation}\label{eq:rational-J0}
 J_0=I_2\otimes
 \begin{pmatrix}
 1&0&2/3&0\\0&0&0&0\\2/3&0&0&0\\0&0&0&0
 \end{pmatrix}.
\end{equation}
The restrictions of its associated unital map to $P'$ and $Q'$ are
UCP and agree on the intersection. Mixing those restrictions with the
depolarizing map $X\mapsto\Tr(X)I_2/4$ admits an ambient CP extension
at precisely the weights $t\ge4/7$. At the threshold one completion is
\begin{equation}\label{eq:rational-repaired}
 J_{\rm repaired}=\frac{3J_0+I_8}{7}\ge0,\qquad
 \rank J_{\rm repaired}=6.
\end{equation}
\end{corollary}

\begin{proof}
The scalar restrictions from \cref{prop:repair}, multiplied by $I_2$,
are UCP. The scalar representative has eigenvalues $4/3,-1/3,0,0$.
For the real vector $v=e_0-2e_2$ one has
$R_0v=-v/3$ and $v^*Cv=0$. Hence every completion direction
$K\otimes C^{\mathsf T}$ vanishes on a product quadratic test
$\xi\otimes v$, while $J_0$ gives $-5\norm\xi^2/3$.
Every mixed completion therefore has least eigenvalue at most
$-(1-t)/3+t/4$, which is negative for $t<4/7$.
At $t=4/7$, the matrix in \eqref{eq:rational-repaired} has eigenvalues
$5/7$ with multiplicity two, $1/7$ with multiplicity four, and zero
with multiplicity two. It is positive and has rank six.
Mixing further with the positive depolarizing Choi matrix proves
feasibility for every larger weight.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=.94\textwidth]{repair-threshold.pdf}
\caption{All eigenvalues of the explicit mixed Choi representative
$(1-t)J_0+tI_8/4$. The smallest branch reaches zero at $t=4/7$.
The product witness in \cref{cor:rational-repair} bounds the least
eigenvalue of every other completion by the same branch, so this
crossing is the compatibility threshold. The positive boundary
completion has rank six.}
\label{fig:repair}
\end{figure}

\section{Phase reconstruction and channel distance}
\label{sec:diamond}

Return to $\rank P=1$ and $0<\lambda=\Tr(PQ)<1$. Let
\[
 C=i[P,Q],\qquad
 D=PQP+P^\perp QP^\perp\in\A.
\]
Separating the $P$-diagonal and off-diagonal corners gives
\begin{equation}\label{eq:phase-effect}
 Q_\theta=e^{-i\theta P}Qe^{i\theta P}
   =\cos\theta\,Q+(1-\cos\theta)D-\sin\theta\,C.
\end{equation}
Since $Q,D\in\Sop$ and $C$ spans its orthogonal complement, this
formula already proves reconstruction of an arbitrary linear
$\Lambda:M_d\to M_m$ from its two restrictions and $\Lambda(Q_\theta)$
when $\sin\theta\ne0$.

\begin{lemma}\label{lem:rankone-diamond}
For Hermitian matrices $G\in M_m$ and $T\in M_d$, the linear map
$\Xi:M_m\to M_d$ defined by $\Xi(\rho)=\Tr(G\rho)T$ satisfies
\begin{equation}\label{eq:rankone-diamond}
 \norm\Xi_\diamond=\norm G_\infty\norm T_1.
\end{equation}
An input state without an ancilla attains this norm.
\end{lemma}

\begin{proof}
The amplified scalar functional $\rho\mapsto\Tr(G\rho)$ has
trace-norm operator bound $\norm G_\infty$. Indeed, duality against a
matrix $B$ of operator norm at most one gives the test matrix
$B\otimes G$, whose norm is at most $\norm G_\infty$.
Tensoring the scalar output with $T$ multiplies its trace norm by
$\norm T_1$. This proves the upper bound at every ancillary size.
The pure input state on an eigenvector attaining the largest absolute
eigenvalue of $G$ attains equality already without an ancilla.
\end{proof}

\begin{theorem}\label{thm:diamond}
Let $\Lambda,\Gamma:M_d\to M_m$ be UCP and agree on $\Sop$.
For $\sin\theta\ne0$, the identity
\eqref{eq:diamond-intro} holds. Ancillas give no advantage in
single-use discrimination of the two adjoint channels.
For any $N$-use adaptive quantum protocol, with arbitrary ancillary
memory and interleaving channels, the total variation distance
between its two final outcome laws is at most
\begin{equation}\label{eq:adaptive}
 \min\left\{1,\
 \frac{N\norm{\Lambda(Q_\theta)-\Gamma(Q_\theta)}_\infty}
              {2c|\sin\theta|}\right\}.
\end{equation}
\end{theorem}

\begin{proof}
Put $\Delta=\Lambda-\Gamma$. Because it vanishes on $C^\perp$,
\begin{equation}\label{eq:rankone-difference}
 \Delta(X)=\frac{\Tr(CX)}{2c^2}\Delta(C),\qquad
 \Delta_*(\rho)=\frac{\Tr(\rho\Delta(C))}{2c^2}C.
\end{equation}
The matrix $\Delta(C)$ is Hermitian. Applying
\cref{lem:rankone-diamond} and \eqref{eq:Cnorms} gives
\[
 \norm{\Delta_*}_\diamond=\frac{\norm{\Delta(C)}_\infty}{c}.
\]
Since \eqref{eq:phase-effect} implies
$\Delta(Q_\theta)=-\sin\theta\,\Delta(C)$, this proves the identity.
The norm-attaining product input from the lemma proves the assertion
about a single use.

For the adaptive bound, compare the two $N$-use protocols by replacing
one channel use at a time. Before each replacement, allow the entire
memory and all previous classical outcomes as the ancillary input.
That replacement changes the trace norm by at most
$\norm{\Delta_*}_\diamond$. The later quantum operations and final
measurement contract trace distance. Summing the $N$ replacements
and dividing by two gives \eqref{eq:adaptive}, capped by one.
\end{proof}

This proves the remaining assertions of \cref{thm:rankone-intro}.
The adaptive protocols in \cref{thm:diamond} can use general quantum
interventions between channel calls. Their bound follows from the
identified full channel and its diamond distance. The invariant-space
theorem in \cref{sec:sequential} concerns the specified L\"uders and
phase operations on the observation carrier.

\Needspace{12\baselineskip}
\begin{corollary}\label{cor:errors}
Suppose the estimates of $\Lambda(Q)$, $\Lambda(D)$ and
$\Lambda(Q_\theta)$ have operator-norm errors at most
$\varepsilon_Q,\varepsilon_D,\varepsilon_\theta$.
The reconstruction of the normalized missing coordinate $\Lambda(C/c)$
from \eqref{eq:phase-effect} has error at most
\begin{equation}\label{eq:error-propagation}
 \frac{|\cos\theta|\varepsilon_Q+
        |1-\cos\theta|\varepsilon_D+\varepsilon_\theta}
       {c|\sin\theta|}.
\end{equation}
When the two static restrictions are known without error, the factor
$1/(c|\sin\theta|)$ is sharp for the diamond distance within any
extension fibre containing a nontrivial segment.
\end{corollary}

\begin{proof}
Solve \eqref{eq:phase-effect} for $\Lambda(C/c)$ and apply the
triangle inequality. For static data without error, \cref{thm:diamond}
is equality for every pair of extensions. A strictly positive ambient
Choi point permits a small nonzero Hermitian perturbation in the
completion direction, so its fibre contains such a segment.
\end{proof}

At $\theta=\pi/2$, only $D$ and $Q_\theta$ appear in the reconstruction.
The factor $c$ is largest at $\lambda=1/2$, where it equals $1/2$.
At $\lambda=0$ or $1$, the commutator vanishes and the endpoint
blind spaces have dimensions $2k$ or $2(d-k)$, respectively.
Every $P$ phase preserves those spaces. The divisions in
\eqref{eq:diamond-intro} and \eqref{eq:error-propagation} are therefore
restricted to the stated nonaligned case.

\section{A question about Kraus rank}\label{sec:open-question}
\begin{question}\label{question:two-kraus-depth}
For every sufficiently large $d$, do two binary instruments on $M_d$
with at most two Kraus operators per branch, the same aggregate and
common positive-definite effects first disagree at length $d^2$?
\end{question}
For $d=q+2$ the construction in \cref{thm:singer} leaves a gap of
$3d-4$ uses. The orbit of one diagonal unitary collapses all
diagonal entries to one frequency. The additional normalizing direction
does not contribute frequencies.

\appendix
\section{The whole restriction family and its positive fibres}
\label{app:whole-fibres}

The following descriptions keep every positive rank and clarify what a
formal extension direction means at a boundary point.

\begin{proposition}\label{prop:formal-fibre}
For arbitrary projections $P,Q\in M_d$, let
$C_1,\ldots,C_b$ be an orthonormal Hermitian basis of
$\Kblind=(P'+Q')_{\rm sa}^{\perp}$. Every Hermiticity-preserving map
annihilating $P'+Q'$ has the unique form
\[
 \Delta(X)=\sum_{\nu=1}^b\Tr(C_\nu X)K_\nu,
 \qquad K_\nu\in\Herm_m.
\]
Thus the formal Hermitian extension space has real dimension $m^2b$.
For any Hermitian extension with Choi matrix $J_0$, its full CP fibre is
\begin{equation}\label{eq:whole-positive-fibre}
 \left\{(K_1,\ldots,K_b):
 J_0+\sum_{\nu=1}^b C_\nu^{\mathsf T}\otimes K_\nu\ge0\right\}.
\end{equation}
Unitality is constant on this fibre. If it contains a strictly positive
Choi point, its affine dimension is $m^2b$; singular fibres retain the
inequality in \eqref{eq:whole-positive-fibre}.
\end{proposition}

\begin{proof}
The trace pairing identifies the annihilator of $P'+Q'$ with its
orthogonal complement, and the displayed orthonormal basis gives the
coordinate formula. Its coefficient maps to $\Herm_m$ are independent,
which gives the dimension. The standard Choi matrix of
$X\mapsto\Tr(C_\nu X)K_\nu$ is
$C_\nu^{\mathsf T}\otimes K_\nu$. Moreover $\Tr C_\nu=0$ because
$I\in P'+Q'$, so every difference vanishes at the identity.
An open neighbourhood of a positive definite matrix stays positive,
proving the interior dimension statement.
\end{proof}

\subsection{A single commutant}

If $P$ has rank one, then $P'\cong\C\oplus M_{d-1}$.
For a UCP map on this algebra, its two Choi blocks are matrices
$A\in M_m^+$ and $F\in M_{(d-1)m}^+$ satisfying
\[
 A+\Tr_{\C^{d-1}}F=I_m.
\]
After grouping the input sectors, every ambient extension has the form
\begin{equation}\label{eq:single-fibre}
 \begin{pmatrix}A&B\\B^*&F\end{pmatrix},
 \qquad B\in M_{m,(d-1)m}.
\end{equation}
The choice $B=0$ is always a UCP extension.

\begin{proposition}\label{prop:single-contraction}
The positive fibre in \eqref{eq:single-fibre} is
\[
 B=A^{1/2}KF^{1/2},\qquad
 K:\ran F\longrightarrow\ran A,\quad\norm K\le1.
\]
Its real affine dimension is $2\rank(A)\rank(F)$.
If $p=\rank A$, $q=\rank F$ and $s_1(K)$ is the multiplicity of the
singular value $1$ of $K$, the full Choi matrix has rank
$p+q-s_1(K)$. In particular, all ranks from $\max(p,q)$ to $p+q$
occur in that fibre.
\end{proposition}

\begin{proof}
Positivity forces $B\ker F=0$ and $B^*\ker A=0$ by the same zero
quadratic-form argument as in \cref{thm:completion}.
On the two supports, congruence by $A^{-1/2}\oplus F^{-1/2}$ reduces
positivity to
$\left(\begin{smallmatrix}I_p&K\\K^*&I_q\end{smallmatrix}\right)\ge0$.
The Schur complement makes this equivalent to $\norm K\le1$.
Multiplication by the two square roots is a real linear isomorphism
between the supported $K$ and $B$ spaces. The contraction ball has a
nonempty interior in its $2pq$-dimensional real matrix space.
Finally, a singular value decomposition of $K$ gives eigenvalues
$1\pm s_j(K)$ and $|p-q|$ additional ones in the normalized block.
Only singular values equal to one create a zero eigenvalue.
Choosing any number from zero to $\min(p,q)$ of them to equal one
proves the rank assertion.
\end{proof}

For $d=4,m=2$, the blocks have sizes $2$ and $6$, and the maximal
fibre dimension is $24$. These positive fibres sit inside the
$60$-dimensional affine space of unital Hermiticity-preserving maps
$M_4\to M_2$. Their intrinsic restriction family has dimension $36$.
The block description remains valid when either block loses rank.

\subsection{Every relative position in the four-dimensional example}

Let $P=E_{00}$ and $Q=W\diag(1,1,0,0)W^*$ for any $W\in U(4)$.
The scalar $\lambda=\Tr(PQ)$ ranges over $[0,1]$.
Three polynomial sections of the common commutant are
\begin{equation}\label{eq:global-sections}
 I_4,\qquad H_Q=\lambda Q-QPQ,\qquad
 H_{Q^\perp}=(1-\lambda)Q^\perp-Q^\perp P Q^\perp.
\end{equation}
Each expression commutes with both projections. For example,
$PQ P=\lambda P$ gives $PH_Q=H_QP=0$, and commutation with $Q$
is immediate. For $0<\lambda<1$, the matrices $H_Q/\lambda$ and
$H_{Q^\perp}/(1-\lambda)$ are the rank-one projections onto the two
spectator sectors. Their complementary central projection has rank
 two. Thus the three sections span $P'\cap Q'\cong\C^3$ in the
interior. At an endpoint one section vanishes and the common
commutant grows to $\C\oplus\C\oplus M_2$.

Combining this with \cref{prop:formal-fibre} gives the whole real
rank table:
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Relative position & $\dim(P'\cap Q')$ & $\dim(P'+Q')$ &
 Formal fibre for $M_4\to M_2$\\
\midrule
$0<\lambda<1$ & $3$ & $15$ & $4$\\
$\lambda=0$ or $1$ & $6$ & $12$ & $16$\\
\bottomrule
\end{tabular}
\end{center}
The unital star algebra generated by $P'$ and $Q'$ is $M_4$ at every relative position.
Indeed, its commutant is
$\spanlin\{I,P\}\cap\spanlin\{I,Q\}=\C I$.
A nontrivial affine function of the rank-one projection $P$ has
spectral multiplicities $1,3$, so it cannot be the rank-two projection
$Q$. The finite-dimensional bicommutant theorem proves the claim.
The generated algebra and the observed linear span are different
objects; a UCP map on $M_4$ need not preserve matrix products.

\section{Instrument restrictions and future probabilities}
\label{app:instruments}

A binary qubit instrument consists of CP maps
$\Phi_0,\Phi_1:M_2\to M_2$ whose sum is trace preserving.
In input-first Choi order it is the full positive family
\begin{equation}\label{eq:instrument-source}
 J_0,J_1\in M_4^+,\qquad
 \Tr_{\mathrm{out}}(J_0+J_1)=I_2.
\end{equation}
Its effects are $E_b=\Phi_b^*(I_2)$, while its aggregate channel is
$\Phi_0+\Phi_1$. Every branch Choi rank is allowed.

\begin{proposition}\label{prop:instrument-fibres}
The normalized Hermitian source in \eqref{eq:instrument-source} has
real affine dimension $28$, with nonempty positive interior.
The effect-preserving direction space has dimension $24$.
The directions preserving both effects and the aggregate channel
have dimension $12$ and are
\[
 (\Delta,-\Delta),\qquad \Delta^*(I_2)=0,
\]
where $\Delta$ is Hermiticity preserving.
These are affine direction statements; a direction is feasible at a
specified point precisely when the corresponding Choi matrices remain
positive.

The full instrument family is equivalent to
$\UCP(M_2\oplus M_2,M_2)$ through
\begin{equation}\label{eq:instrument-duality}
 \Psi(A_0\oplus A_1)=\Phi_0^*(A_0)+\Phi_1^*(A_1).
\end{equation}
\end{proposition}

\begin{proof}
Each Hermitian $4\times4$ Choi matrix has sixteen real coordinates.
The four independent partial-trace equations leave $32-4=28$.
The point $J_0=J_1=I_4/4$ is positive definite and obeys the
normalization, so the positive family has this full affine dimension.
Fixing each effect separately imposes four equations on each branch,
leaving $12+12=24$ directions. On this space, fixing the sum forces
the second branch variation to be the negative of the first. The
single condition $\Delta^*(I_2)=0$ leaves twelve real dimensions.
The partial-trace constraints are surjective, as is seen by variations
$G^{\mathsf T}\otimes I_2/2$ for arbitrary $G\in\Herm_2$.

A map from a direct sum is CP if and only if each summand restriction
is CP. Under trace adjoints, the unit equation for \eqref{eq:instrument-duality}
is trace preservation of $\Phi_0+\Phi_1$. Restriction to
one direct summand recovers each branch, proving the equivalence.
The Choi transformation between a branch and its adjoint is the input/output
swap followed by entrywise conjugation. This preserves positivity and
is an involution; it is not a claim of complete positivity for a map
acting on Choi states.
\end{proof}

The twelve-dimensional fibre can affect future probabilities even
at a strictly positive point. The following formula gives a direct
witness within the complete positive family.

\begin{proposition}\label{prop:future-context}
Put
\[
 Z=\diag(1,-1),\qquad E_0=\tfrac12I_2+\tfrac14 Z,
 \qquad E_1=I_2-E_0.
\]
For $|t|<1/8$, the two maps
\begin{align}
 \Phi_0^t(\rho)&=\Tr(E_0\rho)I_2/2+t\Tr(\rho)Z,\nonumber\\
 \Phi_1^t(\rho)&=\Tr(E_1\rho)I_2/2-t\Tr(\rho)Z
 \label{eq:future-example}
\end{align}
form a binary instrument with strictly positive Choi matrices.
Their effects $E_0,E_1$ and aggregate channel
$\rho\mapsto\Tr(\rho)I_2/2$ are independent of $t$.
For every normalized input state,
\begin{equation}\label{eq:two-step-probability}
 \Pr_t(00\mid\rho)
 =\Tr\bigl(\Phi_0^t(\Phi_0^t(\rho))\bigr)
 =\tfrac12\Tr(E_0\rho)+\tfrac t2.
\end{equation}
Thus a two-step outcome word distinguishes points in this fibre.
\end{proposition}

\begin{proof}
The Choi matrices are
$E_0^{\mathsf T}\otimes I_2/2+tI_2\otimes Z$ and
$E_1^{\mathsf T}\otimes I_2/2-tI_2\otimes Z$.
Their smallest eigenvalue is at least $1/8-|t|$, proving strict
positivity. Since $\Tr Z=0$, their effects are fixed; their sum is
the displayed depolarizing channel. Finally,
$\Tr(E_0I_2/2)=1/2$ and $\Tr(E_0Z)=1/2$ give
\eqref{eq:two-step-probability} directly.
\end{proof}

For the common ambient extension problem, the observed algebra
$Q'\cong M_2\oplus M_2$ determines the \emph{whole} instrument in
\eqref{eq:instrument-duality}. More explicitly, if the two orthogonal
isometries $V_b:\C^2\to\C^4$ identify the two $Q$ sectors, then
\[
 \Phi_b^* = \Lambda\circ\Ad(V_b),\qquad
 J(\Phi_b^*)=(V_b^{\mathsf T}\otimes I_2)J(\Lambda)
                         (\overline{V_b}\otimes I_2)
\]
in input-first order. The congruence preserves positivity, and
$\sum_bV_bV_b^*=I_4$ gives normalization. Hence every instrument
word is constant along a common ambient-extension fibre, while
\cref{prop:future-context} concerns the larger fibre that fixes only
effects and the aggregate channel. The two observation maps are
explicit and their distinct sequential conclusions coexist.

\paragraph{AI assistance.}
AI tools were used in developing arguments, checking calculations,
preparing figures, and editing the exposition. The accompanying rational checker
\texttt{check\_depth.py} compares the two constructions on small carriers
by expanding independent word effects in order of length.
The file \texttt{check\_orbit.py} verifies the cyclic difference counts
and the interpolation identities and signs in small dimensions.
Both files use Python and SymPy.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{Shared} E. Ercan, \emph{Polynomial-time simulation of repeated quantum measurements with shared phases}, \href{https://doi.org/10.5281/zenodo.25481129}{Zenodo 25481129}.
\bibitem{Program} E. Ercan, \emph{The dimension-two threshold for quantum programming on compact homogeneous spaces}, \href{https://doi.org/10.5281/zenodo.25483049}{Zenodo 25483049}.
\bibitem{Singer} J.~Singer, A theorem in finite projective geometry
and some applications to number theory, Trans. Amer. Math. Soc.
\textbf{43} (1938), 377--385.
\href{https://doi.org/10.1090/S0002-9947-1938-1501951-4}{doi:10.1090/S0002-9947-1938-1501951-4}.
\bibitem{Ando}
T.~Ando,
\emph{Structure of operators with numerical radius one},
Acta Sci. Math. (Szeged) \textbf{34} (1973), 11--15.
\href{https://acta.bibl.u-szeged.hu/14381/1/math_034_011-015.pdf}{Original article}.

\bibitem{Arveson}
W.~B.~Arveson,
\emph{Subalgebras of $C^*$-algebras},
Acta Math. \textbf{123} (1969), 141--224.

\bibitem{ChiribellaDArianoPerinotti}
G.~Chiribella, G.~M.~D'Ariano and P.~Perinotti,
\emph{Theoretical framework for quantum networks},
Phys. Rev. A \textbf{80} (2009), 022339.
Author preprint: \arxiv{0904.4483}.

\bibitem{GrigolettoTicozzi}
T.~Grigoletto and F.~Ticozzi,
\emph{Exact model reduction for discrete-time conditional quantum dynamics},
IEEE Control Systems Lett. \textbf{8} (2024), 550--555.
Author preprint: \arxiv{2403.12575}.

\bibitem{RudingerEtAl}
K.~Rudinger, G.~J.~Ribeill, L.~C.~G.~Govia, M.~Ware, E.~Nielsen,
K.~Young, T.~A.~Ohki, R.~Blume-Kohout and T.~Proctor,
\emph{Characterizing mid-circuit measurements on a superconducting qubit
using gate set tomography}, author preprint (2021), \arxiv{2103.03008}.

\bibitem{WangLiuYing}
Q.~Wang, J.~Liu and M.~Ying,
\emph{Equivalence checking of quantum finite-state machines},
author preprint (2019; revised 2022), \arxiv{1901.02173}.

\bibitem{DritschelRovnyak}
M.~A.~Dritschel and J.~Rovnyak,
\emph{The operator Fej\'er--Riesz theorem},
author preprint (2009), \arxiv{0903.3639}.

\bibitem{JaquesRahaman}
S.~Jaques and M.~Rahaman,
\emph{Spectral properties of tensor products of channels},
J. Math. Anal. Appl. \textbf{465} (2018), no.~2, 1134--1158.
\href{https://doi.org/10.1016/j.jmaa.2018.05.052}{doi:10.1016/j.jmaa.2018.05.052}.

\bibitem{Halmos}
P.~R.~Halmos,
\emph{Two subspaces},
Trans. Amer. Math. Soc. \textbf{144} (1969), 381--389.
\href{https://doi.org/10.2307/1995288}{doi:10.2307/1995288}.

\bibitem{HJRW}
T.~Heinosaari, M.~A.~Jivulescu, D.~Reeb and M.~M.~Wolf,
\emph{Extending quantum operations},
J. Math. Phys. \textbf{53} (2012), 102208.
Author preprint: \arxiv{1205.0641}.

\bibitem{Hildebrand}
R.~Hildebrand,
\emph{Spectrahedral cones generated by rank 1 matrices},
author preprint (2014), \arxiv{1409.4781}.

\bibitem{PipeleersVandenberghe}
G.~Pipeleers and L.~Vandenberghe,
\emph{Generalized KYP lemma with real data},
\href{https://www.seas.ucla.edu/~vandenbe/publications/gkyp.pdf}{author-hosted article}.

\bibitem{Watrous}
J.~Watrous,
\emph{The Theory of Quantum Information},
Cambridge University Press, 2018.
\href{https://cs.uwaterloo.ca/~watrous/TQI/}{Author's book page}.

\bibitem{ZhuravlevFilippov}
V.~A.~Zhuravlev and S.~N.~Filippov,
\emph{Quantum state tomography via sequential uses of the same
informationally incomplete measuring apparatus},
author preprint (2020; revised 2021), \arxiv{2004.00966}.

\end{thebibliography}
\end{document}